\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Consecutive multiplicatively dependent triples]{Counting multiplicatively dependent translates\\ and conditional finiteness for triples}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.dependent-triples-rational-abc}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Counting multiplicatively dependent translates and conditional finiteness for triples},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIIc}}
\begin{document}
\begin{abstract}
We count $1<a<b<c\le H$ with both the original and the translated
triple multiplicatively dependent and every pair independent in each.
For the unit shift the count is $O_\epsilon(H^\epsilon)$ for
every $\epsilon>0$, with finitely many triples per fixed pair of
relations. Traces on two fibres exclude polynomial families in all
degrees. For a fixed positive integral shift $s$ we obtain
$O_s(H^{1/8})$, a power expansion governed by polynomial families,
and a joint radical bound $O_s((abc)^{7/8})$.
Three fixed distinct offsets give a subpower bound.
Under rational $abc$ we obtain a strict radical deficit relative to $bc$ and
finiteness on each fixed curve for two consecutive full rows.
Either a truncated inequality on the product of two marked lines
or a four-term radical inequality then implies finiteness.
With dependent pairs allowed, rational $abc$ alone gives finiteness
for three consecutive rows outside two known families, answering
a question of Bennett, Pink and Vukusic conditionally. We also
treat arbitrary offsets and higher-dimensional tuples.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIIc}{Consecutive multiplicatively dependent triples}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Two integers greater than one are multiplicatively dependent if
a nonzero integer relation between their logarithms holds. A triple
is dependent if its three logarithms are linearly dependent over
$\mathbb Q$. The position of a dependent pair matters for the
problem of consecutive triples. In this paper we distinguish the
two smallest entries from the largest one.

Vukusic and Ziegler~\cite[Question~3]{VZ} ask whether there are
infinitely many triples $1<a<b<c$ for which
\[
 (a+i,b+i,c+i),\qquad i=0,1,2,
\]
are all dependent, excluding triples containing both $2$ and $8$.
The exclusion removes an infinite family. Both $(2,8)$ and $(3,9)$
are dependent pairs, and choosing $c+2=2^u5^v$ with $c>8$
forces a dependence in the third row as well. Bennett, Pink and
Vukusic~\cite[Theorem~1.3]{BPV} classified the case $a=2$
and answered the original question affirmatively. Their second
family is
\[
 (a,b,c)=(2,2^t-2,2^{2t}-2^{t+1}),\qquad t\ge3.
\]
Here $c=2^t b$, $c+1=(b+1)^2$ and $b+2=2^t$. They ask
in~\cite[Question~1.4]{BPV} whether infinitely many triples remain
once both families are removed. A dependent triple
whose every pair is independent is called \emph{fully dependent},
or $3$-multiplicatively dependent in~\cite{VZ}. Question~4 of
that paper concerns only two consecutive fully dependent rows.

For the count below, a full row means a fully dependent triple.
For a finite set $J$ of nonnegative integer offsets containing zero,
let $N_J(H)$ count triples $1<a<b<c\le H$ such that the
row at every $h\in J$ is full. Permitting all orders of the entries
multiplies this count by six. Throughout, $\operatorname{rad}(m)$ denotes the product of the
distinct prime divisors of the positive integer $m$. In the conditional results we assume
the rational $abc$ conjecture in the form
\[
 C\ll_\epsilon\operatorname{rad}(ABC)^{1+\epsilon}
 \quad (A+B=C,\quad A,B,C\in\mathbb Z_{>0},\quad (A,B)=1)
\]
for each $\epsilon>0$. All logarithms are natural.

\begin{theorem}[Unconditional counts]\label{md:count}
For fixed positive integers $s<t$, $H\ge2$ and $\epsilon>0$,
\[
 \begin{split}
  N_{\{0,s\}}(H)&\ll_s H^{1/8},\\
 N_{\{0,s,t\}}(H)&\ll_{s,t,\epsilon} H^\epsilon.
 \end{split}
\]
\end{theorem}

The unit shift admits the stronger conclusion below.
\begin{theorem}[Two consecutive full rows]\label{th:main}
Unconditionally, for every $\epsilon>0$,
\[
                N_{\{0,1\}}(H)\ll_\epsilon H^\epsilon .
\]
For each fixed pair of primitive integral exponent vectors with
all components nonzero, only finitely many such increasing triples
realize those two relations.
\end{theorem}

For general $s$ the power expansion below describes the possible
obstruction to a subpower count. Theorem~\ref{th:main} forces
$\kappa_{1,d}=0$ for every $d$.

\begin{theorem}[Power terms and polynomial families]\label{md:expansion}
Fix $s\ge1$. There are nonnegative real algebraic numbers
$\kappa_{s,d}$ for $d\ge8$ such that for every integer $M\ge8$,
\[
 N_{\{0,s\}}(H)=\sum_{d=8}^M \kappa_{s,d}H^{1/d}
                      +O_{s,M}\bigl(H^{1/(M+1)}\bigr).
\]
Exactly one of the following possibilities holds.
\begin{enumerate}
\item For every $\epsilon>0$ one has
$N_{\{0,s\}}(H)\ll_{s,\epsilon}H^\epsilon$.
\item For some integer $d\ge8$ the leading term is
$\kappa_{s,d}H^{1/d}$ with $\kappa_{s,d}>0$ and remainder
$O_s(H^{1/(d+1)})$.
\end{enumerate}
The second possibility holds if and only if there are three
polynomials with integer coefficients, the last nonconstant,
giving ordered triples with both rows full at every sufficiently
large positive integer argument.
\end{theorem}

Sections~\ref{sec:count} and~\ref{sec:trace} prove the unconditional
results. Theorem~\ref{r2alt:main} and Corollary~\ref{a:four} give
two sufficient hypotheses for finiteness at unit spacing. For three
consecutive rows we also allow dependent pairs.

\begin{theorem}\label{md:all}
Assume rational $abc$. There are only finitely many triples
$1<a<b<c$ for which $(a+i,b+i,c+i)$ is multiplicatively dependent
for $i=0,1,2$, subject to
\[
 (a,b)\ne(2,8),\qquad
 (a,b,c)\ne(2,2^t-2,2^{2t}-2^{t+1})\quad(t\ge3).
\]
\end{theorem}

We isolate first a result which allows a dependent pair with the
largest entry in any row.

\begin{theorem}\label{md:top}
Assume rational $abc$. There are only finitely many triples
$1<a<b<c$ for which each of the three rows is multiplicatively
dependent and $(a+i,b+i)$ is independent for every $i=0,1,2$.
\end{theorem}

Equivalently, along any infinite sequence of distinct solutions of
the dependency conditions at least one row must contain a dependent
pair of its two smallest entries, apart from finitely many exceptions.
A dependence between the largest entry and a smaller one is permitted
by the theorem. For instance, $(6,8,48)$ gives the rows
$(6,8,48)$, $(7,9,49)$ and $(8,10,50)$. Here $48=6\cdot8$,
$49=7^2$ and $10^6=8\cdot50^3$.

Theorem~\ref{md:step} treats any fixed $0<s<t$ in place of
$1,2$. It allows a dependent smaller pair in a
single row. The fixed-smallest-coordinate case is proved separately
because the unit-step classifications need not hold for other
spacings. Theorem~\ref{md:allcounts} counts solutions with pair
dependence allowed for every fixed set of at least three offsets.
For example, for shifts $0,1,2$ the count up to $H$ under rational
$abc$ is
\[
 \frac{(\log H)^2}{2\log 2\log 5}
 +\left(\frac{1}{\log 2}+\frac{1}{2\log 5}\right)\log H
 +O\big((\log H)^{1-\eta}\big)
\]
for some $\eta>0$. The two families contribute separately to the
coefficient of $\log H$. Theorems~\ref{md:many} and~\ref{md:dilate}
treat larger tuples and allow the spacing to vary under a
coprimality condition. Proposition~\ref{md:prefix} and
Corollary~\ref{md:quad} also allow the support of a relation
to vary from row to row.

\subsection*{Relation to earlier and concurrent work}
Shparlinski and Sleiman~\cite{ShSl} bound the number of triples
in a box for which the two rows at shifts $0,1$ are fully
dependent. Their pairwise independence requirement excludes
some of the cases that matter for~\cite[Question~1.4]{BPV}.
In particular, for a row whose two smaller entries already
form a dependent pair one cannot infer full dependence from
dependence. We keep this case and require the third shift.
Our conclusion under rational $abc$ is finiteness outside
the two specified families, with no effective upper bound on
the entries. For two full rows at unit spacing,
Theorem~\ref{th:main} replaces the exponent $1/2$ in
\cite[Theorem~1.1]{ShSl} by every positive exponent. For an
arbitrary fixed spacing the exponent in Theorem~\ref{md:count}
is $1/8$. Neither bound by itself decides infinitude.

We intersect the two surfaces in three-dimensional space. A
bound on divisors on each small-degree component makes the
exceptional curves independent of $H$. This is important because
the integral-point argument on those curves is not uniform.

We state our use of rational $abc$ as a hypothesis. The scope
statement in OpenAI's documentation~\cite{Scope383} reports
the inequality in precisely the positive coprime integer form
displayed above, and also reports a computation of its optimal
constant for rational $\epsilon>0$. We use only the stated
inequality for the results on three or more rows. We have not
independently checked that formal development. The bound

\eqref{md:paircut} below specifies how a single admissible
constant determines the finite search for the coefficients of
Theorem~\ref{md:allcounts}.

\subsection{Proof strategy and dependencies}
The unconditional argument in Section~\ref{sec:count} uses
bounded integer relations to produce curves. On components of
bounded degree, divisor orders bound the relations independently
of the height. This allows us to use Siegel's theorem on a fixed
finite list, then analyze the possible polynomial parametrizations.
Normalized root moments and the first omitted Laurent coefficient
exclude every one-pole component of degree at most seven.
The uniform integral-point estimate of Castryck, Cluckers, Dittmann
and Nguyen controls the remaining components.
For $s=1$ the fibres over $0$ and $-1$ constrain the traces of
single coordinates and of their products. Section~\ref{sec:trace}
uses this to exclude all degrees, including curves with two poles
for the fixed-relation assertion.

The main use of $abc$ is the lower bound for the radical of three
consecutive integers. Applied to the largest column, it leaves only
a negligible contribution from primes shared by all three entries.
We use the resulting distribution of support to determine two
independent exponent relations. Their orthogonal line prescribes
the logarithms up to an error exponentially small on the logarithmic
scale. A second difference rules out this approximation. If a
dependent pair occurs, a separate analysis of the exponents in that
pair is necessary. For a dependent pair of the two smaller entries
we use a lower bound for a linear form in logarithms to justify a
different comparison of local expansions. We first prove the
following special case.

\begin{theorem}\label{md:main}
Assume the rational $abc$ conjecture. Only finitely many triples of integers
$1<a<b<c$ make all three triples
\[
 (a+i,b+i,c+i),\qquad i=0,1,2,
\]
fully dependent.
\end{theorem}

Theorem~\ref{md:main} is the case of three full rows in
Question~3. Rational $abc$ is the only conjectural input in
Sections~\ref{sec:full}--\ref{sec:many}. No implication from
Beal's assertion is used.

\section{Radical constraints in full rows}\label{sec:full}
Suppose Theorem~\ref{md:main} fails. Take a sequence with $c\to\infty$,
set $T=\log c$, and pass to a subsequence with
\[
 \frac{\log a}{T}\to x,\qquad \frac{\log b}{T}\to y,
 \qquad 0\le x\le y\le1.
\]
For $n=a,b,c$ write $n_i=n+i$. In each row choose the primitive
integer relation
\begin{equation}\label{md:rel}
 a_i^{p_i} b_i^{q_i} c_i^{r_i}=1.
\end{equation}
Its three exponents are nonzero. The matrix of prime valuations has
rank two over $\mathbb Q$. The cross product of two independent rows
of that matrix shows that the primitive vector is unique up to sign
and has entries $O(T^2)$. Indeed each nonzero order is bounded
by $\log(c+2)/\log 2$, and every component of the cross product
is a difference of two products of such orders.

We assume rational $abc$ throughout Sections~\ref{sec:full}--\ref{sec:many}.
\begin{lemma}[Column radicals]\label{lem:column}
Along the sequence above the normalized log radical of three
consecutive entries is at least twice the normalized logarithm of
the first entry, up to $o(1)$. For two entries with fixed nonzero
difference the corresponding multiplier is one.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:column}]
Applying $abc$ to $1+n(n+2)=(n+1)^2$ gives
\begin{equation}\label{md:abc}
 \log\operatorname{rad}(n_0 n_1 n_2)\ge 2\log n-o(T)
\end{equation}
on our sequence. This follows by first using any fixed positive
exponent loss, then letting it tend to zero. We use the same
convention for other applications of $abc$. In particular,
if $X,Y$ are positive integers with fixed nonzero difference
and $X\to\infty$, then
\begin{equation}\label{md:twoabc}
 \log\operatorname{rad}(XY)\ge (1-o(1))\log X.
\end{equation}
The common divisor of the two terms divides their difference,
so passing to a primitive sum costs only a bounded factor.
\end{proof}

For each row assign weight to each pair $ac,bc,ab$ by summing
$\log p/T$ over primes dividing just those two entries. We pass
to a subsequence so that all nine limits exist. A row with two
positive limiting weights is called mixed.

\begin{lemma}[Saturation of the two differences]\label{lem:weights}
After passage to a subsequence each difference $c-a,c-b$ has
logarithm $T+o(T)$. The limiting weights of $ac$ and of $bc$
each sum to one. Moreover $1/3\le x\le y\le3x/2$, and the
primitive vector of every mixed row may be held fixed.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:weights}]
By \eqref{md:rel}, each prime in a row occurs in at least two
entries. In particular $\operatorname{rad}(c_0c_1c_2)$ divides
$(c-a)(c-b)$. Each difference has logarithm at most $T$, so
\begin{equation}\label{md:diff}
 \log(c-a)=T+o(T),\qquad \log(c-b)=T+o(T).
\end{equation}
The total logarithm of primes dividing all three entries of a row
is $o(T)$, since such a prime occurs in both differences. More
precisely the radical of all the $c_i$ divides
$\operatorname{lcm}(c-a,c-b)$, whence the logarithm of the gcd of
the differences is $o(T)$.

Let $u_i,v_i,w_i$ be the limiting logarithms, divided by $T$, of
the products of primes shared by exactly the pairs $ac,bc,ab$ in
row $i$. Primes
repeated in a fixed column in two rows divide $2$ and affect none
of the limits. The products for $ac$ and $bc$ divide $c-a$ and
$c-b$ respectively, up to that bounded repetition. Thus each of their normalized sums is at most one. The
radical of column $c$ has normalized logarithm at least two,
while primes shared by all three entries have vanishing contribution.
Both upper bounds must be attained. This proves
\begin{equation}\label{md:weights}
 \sum_i u_i=\sum_i v_i=1,\qquad
 t=\sum_i w_i,\qquad 2y\le1+t\le3x .
\end{equation}
Indeed the normalized radical of column $b$ is $1+t$ and is
at least $2y$ by~\eqref{md:abc}. The normalized radical of column
$a$ is also $1+t$ and is at most $3x$ by comparison with the
full product $a_0a_1a_2$.
In particular $x\ge1/3$. We also have
\begin{equation}\label{md:row}
 u_i+w_i\le x,\qquad v_i+w_i\le y,\qquad u_i+v_i\le1.
\end{equation}
For a prime shared by just two entries, their exponents in
\eqref{md:rel} have opposite signs. Thus at most two weights are
positive in each row. Any two pairs share an entry, so
\eqref{md:row} gives $u_i+v_i+w_i\le1$.

In a mixed
row the primitive exponent vector is fixed, up to passing to a
subsequence. Indeed, for a pair of positive weight $\theta$, some
prime in the pair has the sum of its two valuations at most
$5/\theta$ for all sufficiently large $T$. Otherwise the product of
the two entries would exceed $\exp(2T+o(T))$. Hence only finitely
many ratios of the two exponents are possible. Two such ratios
determine the vector.
\end{proof}

\section{At least two mixed rows}
We use the following elementary height observation. A rational
number $m/n$ in lowest terms is called small in this proof if
$\log\max\{|m|,|n|\}=o(T)$.
A bounded number of sums, products and quotients of small rationals
remain small when defined. Thus a linear equation in $a$ with small
coefficients must be an identity, since $x>0$.

\begin{lemma}[Two mixed rows]\label{lem:mixed}
Under the hypotheses of Theorem~\ref{md:main}, any infinite
sequence as in Section~\ref{sec:full} has at least two mixed rows.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:mixed}]
If no row is mixed, $t=0$ would imply $x\le y\le1/2$, and at least
two rows would be needed for each of $ac$ and $bc$. Thus $t>0$.
The three pairs must occupy distinct rows. By \eqref{md:row},
$x=y=1$, and then $t=1$. Let $ac,bc,ab$ occupy rows $i,j,k$
respectively. The rationals
\[
 U=\frac{c+i}{a+i},\qquad V=\frac{c+j}{b+j},\qquad W=\frac{b+k}{a+k}
\]
are small, since each gcd has logarithm $T+o(T)$.
Eliminating $b,c$ gives a linear equation in $a$, so
\[
 U=VW,\qquad (U-1)i=(U-V)k+(V-1)j .
\]
All three ratios exceed one, hence $i$ lies strictly between $j$ and
$k$. Now
\[
 b+i=W(a+j)+D,\qquad D=W(k-j)+i-k\ne0,
\]
as $(k-i)/(k-j)<1$. To obtain this expression, replace
$a+k$ by $(a+j)+(k-j)$ in $b+k=W(a+k)$. Both $b+i$ and $a+j$ have radical of logarithm
$o(T)$ by their row weights. Clearing the small denominators of
$W,D$ and dividing out the common gcd gives a primitive sum of log
height $T+o(T)$ and log radical $o(T)$. Indeed that gcd divides the
cleared nonzero constant of log size $o(T)$. This contradicts $abc$.

If just one row is mixed and either $ac$ or $bc$ is missing from
it, the other two rows must supply that pair. If one supplies its
whole weight $1$, then $y=1$, hence $t\ge1$. Each row must then
have total weight $1$, each pair has total $1$, and the two
unmixed rows exhaust two pairs. This contradicts the presence of
a mixed row. If both other rows are needed for the missing pair,
the mixed row must alone supply weight $1$ for the other pair
incident with $c$, leaving no room for a second weight.
Thus the mixed row $i$ has both $ac$ and $bc$, and each needs a
further row, say $j$ and $k$ respectively. Then $t=0$ and
\eqref{md:weights}--\eqref{md:row} force
\[
 x=y=1/2,\qquad u_i=v_i=u_j=v_k=1/2 .
\]
In row $i$ all the logarithmic size of each entry is already
accounted for by its indicated primes taken once. Thus each of
the two pairs has a prime occurring to order one on both entries,
so \eqref{md:rel} gives $c_i=a_i b_i$ exactly.

Write $A=a_i$, $B=b_i$, $e=j-i$, $f=k-i$.
The gcd of $A+e$ and $AB+e$ divides $e(B-1)$ and has logarithm
$T/2+o(T)$. Interchanging the two variables at offset $f$ shows
that both
\[
 U=\frac{B-1}{A+e},\qquad V=\frac{A-1}{B+f}
\]
are small. The identity $A-1=UV(A+e)+V(1+f)$ implies
$UV=1$ and $1+e+V(1+f)=0$. Since $V>0$ this is impossible for
$\{e,f\}=\{1,2\},\{-1,1\}$ or $\{-2,-1\}$.
There are therefore at least two mixed rows.
\end{proof}

\section{A rational direction for the three logarithms}\label{sec:dir}
\begin{lemma}[Independence and rational direction]\label{lem:ray}
The two fixed vectors of Lemma~\ref{lem:mixed} are independent.
They determine rational $x,y$ with $y<1$, and each row vector
annihilates $(x,y,1)$ for all sufficiently large $T$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:ray}]
Fix the vectors of two mixed rows along a subsequence.
Each is orthogonal to $(x,y,1)$. If proportional, they can be
taken equal to $(p,q,r)$. Subtract the two logarithmic equations
and divide by the difference of offsets. This gives
\[
  p/a+q/b+r/c=O(a^{-2}).
\]
The case $x<y$ is impossible, since multiplying by $a$ would
give $p=0$. If $x=y=1$, then $p+q+r=0$, and
two shifted relations would force the same weighted geometric mean
identity on both rows. More explicitly the singleton sign must
occur at the middle entry $b$. For the smaller offset $i$ there
is $0<\lambda<1$ with $b_i=a_i^\lambda c_i^{1-\lambda}$.
The function $(a_i+s)^\lambda(c_i+s)^{1-\lambda}$ has derivative
strictly greater than one for $s\ge0$ by the strict weighted
arithmetic--geometric mean inequality applied to the reciprocals.
This excludes the second identity. If $x=y<1$, multiplying the
last display by $a$ gives $a/b\to -p/q\in(0,1]$. Equality to one
would imply $r=0$ by orthogonality. Hence $|q|>|p|$, and
$r=-x(p+q)$ has the sign of $p$. No prime can occur on just $ac$
in either fixed row, and the remaining row cannot supply its
total weight $1$ since $x<1$. This proves independence.

The two fixed vectors now force $x,y$ to be rational and
\begin{equation}\label{md:ray}
 \log a=xT+O(1/a),\qquad \log b=yT+O(1/a).
\end{equation}
Indeed the submatrix of the first two columns is invertible
since a linear combination supported only at the last entry
would have to annihilate $(x,y,1)$ as well. Subtracting the two
identities for $(xT,yT,T)$ from the logarithmic equations leaves
a fixed invertible system for the two errors. The right-hand sides
are $O(1/a)$ because each shift changes a logarithm by $O(1/a)$. If $y=1$ then
$c-b=O(c/a)$, contrary to \eqref{md:diff}. Thus $y<1$.
For \emph{every} row, including a possible unfixed row, we have
\[
 (p_i x+q_i y+r_i)T=O(T^2/a).
\]
The parenthesis belongs to a fixed discrete subgroup of $\mathbb Q$,
so it vanishes exactly for all sufficiently large $T$.
\end{proof}

\section{The second-order obstruction}\label{sec:second}
Write $\Delta^2 f=f_2-2f_1+f_0$. In what follows, rationals with
numerator and denominator bounded by a fixed power of $T$ vanish
exactly if they are exponentially small in $T$.

\begin{proof}[Proof of Theorem~\ref{md:main}]
By Lemmas~\ref{lem:weights}--\ref{lem:ray} it remains to exclude
the two cases $x<y<1$ and $x=y<1$.
First let $x<y$. Set $\lambda_i=q_i/p_i$, $U=\log a-xT$,
$V=\log b-yT$. Expansion of \eqref{md:rel} gives
\[
 U+\lambda_i V=-i/a+O\big(T^2(a^{-2}+b^{-1})\big).
\]
Since $b/a$ grows exponentially, subtracting rows zero and one
gives $|V|\gg 1/(aT^2)$. Taking second differences now gives
\[
 \Delta^2\lambda=O\big(T^4(1/a+a/b)\big)=0
 \quad\text{for all sufficiently large }T
\]
by the denominator bound. The $\lambda_i$ are affine in $i$, and
two are already fixed, so all three are fixed with nonzero slope
$L$. The coefficient $r_i/p_i=-x-y\lambda_i$ is affine as well.
In the exact second difference of the logarithmic equations
the unshifted logarithms cancel. More precisely the three
surviving expressions are the second differences of
$\log(1+i/a)$, $\lambda_i\log(1+i/b)$ and
$(-x-y\lambda_i)\log(1+i/c)$. The first contributes
$-1/a^2+O(a^{-3})$, and the second contributes $2L/b+O(b^{-2})$
because $\Delta^2(i\lambda_i)=2L$. We obtain
\[
 0=-1/a^2+2L/b+O(a^{-3}+b^{-2}+c^{-1}).
\]
But $y\le3x/2<2x$ by \eqref{md:weights}, and $y<1$. Multiplication
by $b$ yields $L=0$, a contradiction.

Finally suppose $x=y<1$. By \eqref{md:ray}, $b-a$ is bounded, so
fix $b-a=D>0$ on a subsequence. Here $p_i+q_i\ne0$ since $r_i\ne0$.
With $\mu_i=q_i/(p_i+q_i)$ the equations become
\[
 x\log(c+i)=\log(a+i)+\mu_i\log(1+D/(a+i)).
\]
Subtract row zero and multiply by $a$. This gives
$i+D(\mu_i-\mu_0)=O(a/c+T^2/a)$, hence $\mu_i=\mu_0-i/D$
exactly. Again the three coefficients are fixed. Take the second
difference and multiply by $a^2$. The left side tends to zero because the second difference of
$\log(c+i)$ is $O(c^{-2})$ and $a/c\to0$.
For the right side use
\[
 \log(1+D/(a+i))=\frac{D}{a}-\frac{2iD+D^2}{2a^2}
                                      +O(a^{-3}).
\]
Thus the right side tends to
\[
 -\tfrac12\Delta^2\big(i^2+\mu_i(2iD+D^2)\big)=1.
\]
\end{proof}

\begin{remark}
For three full rows the support estimates and the second-order
argument suffice under rational $abc$. The proof gives no
effective cutoff for the remaining finite set.
\end{remark}

\section{Allowing dependent pairs with the largest entry}\label{sec:pair}

We now prove Theorem~\ref{md:top}. Suppose infinitely many distinct
triples satisfy its hypotheses. Use $T,x,y$ and the row notation of
Section~\ref{sec:full} after passage to a subsequence. A row that
is not full has exactly one dependent pair, involving $c_i$. Indeed,
two dependent pairs make all three entries powers of one base and
would contradict independence of $(a_i,b_i)$.

\subsection{At most one pair row}
\begin{lemma}[The exceptional row and its weights]\label{lem:onepair}
Along an infinite sequence as above, exactly one row contains
a dependent pair after deletion of finitely many terms. In that
row write the smaller entry of the pair as $d_k$ and put
$z=\lim(\log d_k)/T$. Then $x\ge1/3$, and $2z\le 1+s$, where
$s$ is the limiting normalized log radical of $c_k$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:onepair}]
In a dependent pair $(d_i,c_i)$ with $d_i<c_i$ we can write
\[
 d_i=A^m,\qquad c_i=A^n,\qquad 1\le m<n,\qquad (m,n)=1,
 \qquad A\in\mathbb Z_{\ge2}.
\]
This follows by writing the positive rational ratio of the two logs
as $m/n$ and comparing prime orders in $d_i^n=c_i^m$.
If there are two such rows, both of their largest entries are powers
of exponent at least two. At least one exponent is at least three
for large $c$, since two distinct large squares differ by more than
two. Thus the normalized log radical of $c_0c_1c_2$ is at most
$1+1/2+1/3+o(1)$, contradicting~\eqref{md:abc}. By
Theorem~\ref{md:main} we may therefore fix exactly one pair row
$k$, and write $i,j$ for the other two row indices.

In all rows a prime of $c_\ell$ occurs in at least one of
$a_\ell,b_\ell$. Hence~\eqref{md:diff} and the negligible
contribution of primes shared by all three entries persist. In
the two full rows retain $u_\ell,v_\ell,w_\ell$ as before.
In the pair row record only the radical of $c_k$, assigning its
limiting weight $s$ to $u_k$ in case $d=a$ and to $v_k$ in case
$d=b$. Put the other two weights in row $k$ equal to zero.
These conventions ignore primes dividing only the free entry.
They give
\begin{equation}\label{eq:pairbudget}
 \sum_\ell u_\ell=\sum_\ell v_\ell=1,\qquad
 w_i+w_j\le s,\qquad 0\le s\le\lim 1/n .
\end{equation}
The first equalities follow by the two differences as in
Section~\ref{sec:full}. The inequality follows by adding the
two full-row bounds $u_\ell+v_\ell+w_\ell\le1$.
Here and below we pass to a subsequence on which $m,n$ are fixed
or $n\to\infty$. The normalized radical of the column $d$
is exactly $1+w_i+w_j$. Indeed all primes of $d_k$ also divide
$c_k$ and the repetitions between shifts cost only $O(1)$.
Writing $z=x$ if $d=a$ and $z=y$ if $d=b$, we deduce
\begin{equation}\label{eq:paircol}
 2z\le1+w_i+w_j\le 1+s,\qquad
 1\le3x,\qquad z=\lim m/n .
\end{equation}
For the middle inequality use $u_\ell\le x$ in every row.
In particular $a$ grows exponentially in $T$.
\end{proof}

\subsection{Fixing the direction in the presence of a pair}
\begin{lemma}[Reduction to a fixed pair of powers]\label{lem:fixedpowers}
Under the assumptions of Lemma~\ref{lem:onepair} one may fix the
coprime exponents $m,n$ of the pair along a subsequence. The
smaller entry of that pair must be $a_k$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:fixedpowers}]
Use $(n,0,-m)$ or $(0,n,-m)$ for the relation in row $k$.
The full rows have primitive vectors as before. We record the
following consequences of the preceding proof.
\begin{enumerate}
\item If two independent row vectors are fixed on a subsequence,
the proof of~\eqref{md:ray} gives rational $x,y$, the errors
$O(1/a)$ and $y<1$. Every row vector is then exactly orthogonal
to $(x,y,1)$ for large $T$. This also holds for the pair vector
because $m,n=O(T)$.
\item If $x=y$, the last argument in Section~\ref{sec:second}
gives a contradiction. Indeed $r_\ell\ne0$ in every row, and
$p_\ell+q_\ell=-r_\ell/x$ never vanishes. The argument allows
either $p_k=0$ or $q_k=0$.
\item If $x<y$ and $d=b$, the pair relation gives
$V=\log b-yT=O(1/b)$ by subtracting the shift $k$ from its
logarithms. For two fixed full vectors the expansions give
$U=\log a-xT=-\ell/a+O(a^{-2}+b^{-1})$ at $\ell=i,j$,
an impossibility. For unfixed full vectors one gets
$U=-\ell/a+O(T^2(a^{-2}+b^{-1}))$ by dividing the row equation
by $p_\ell$. Subtraction is still impossible since $b/a$ grows
exponentially.
\item If $x<y$ and $d=a$, all $p_\ell$ are nonzero. The first
part of the second-difference argument in Section~\ref{sec:second}
shows that $\lambda_\ell=q_\ell/p_\ell$ is affine in $\ell$
with nonzero slope and $\lambda_k=0$. The expansion there gives
a contradiction whenever $y<2x$. For this conclusion the only
size assumptions needed are $x<y<1$ and $y<2x$.
\end{enumerate}

If $n\to\infty$, then $s=0$ and both full rows have total weight
one, with $w_i=w_j=0$. In the paired column the two weights
sum to one and are individually at most $z\le1/2$ by
\eqref{eq:paircol}. They therefore equal $1/2$ and each other
weight incident with $c$ in a full row also equals $1/2$. Both
full rows are mixed and thus have fixed vectors. These are
independent by the proportionality argument in Section~\ref{sec:dir},
which only uses the two fixed full rows and the fact that
$\sum u_\ell=1$ with $u_k\le x$. Part 1 now gives $m/n=z$
exactly. This contradicts unbounded $n$ in lowest terms.

We may take $m,n$ fixed. If either full row is mixed, its vector
is fixed, and independent of the pair vector by its nonzero entry
in the free column. For $d=b$, we have $y=m/n<1$, so
$u_i+u_j=1$ and $u_i,u_j\le x\le y<1$ force both $u_i,u_j>0$.
Also $v_i+v_j=1-s\ge1/2$, so one full row is mixed. Parts 1--3
give the required contradiction.
\end{proof}

\subsection{The pair formed by the smallest and largest entries}
\begin{proof}[Proof of Theorem~\ref{md:top}]
By Lemma~\ref{lem:fixedpowers}, $d=a$ and $x=m/n<1$. If a full row is mixed, the first, second and fourth observations in its proof
leave only $2x\le y<1$, hence $x<1/2$. Then
$u_i+u_j=1-s\ge1-1/n\ge1-x>x$ forces both $u_i,u_j>0$.
Also $v_i,v_j>0$ since they sum to one and are at most $y<1$.
In each full row both exponents at $a,b$ are opposite in sign
to the exponent at $c$, giving $\lambda_i,\lambda_j>0$.
An affine function with a zero at $k$ and positive values at the
two other indices must have $k=0$ or $k=2$. One full row has
offset $h=\ell-k=\pm2$. But
\[
 \gcd(a_\ell,c_\ell)=\gcd(A^m+h,A^n+h)
       \ \mid\ \big|(-h)^n-(-h)^m\big|.
\]
The bound is fixed and nonzero, contradicting $u_\ell>0$.

It remains to consider two unmixed full rows. Since $v_i+v_j=1$
and $u_i+u_j=1-s>0$, we may write $v_i=1$, $u_j=1-s$ and
$w_i=w_j=0$. In particular $y=1$, and
\[
  1-x\le1-s=u_j\le x\le1/2
\]
by $s\le1/n\le x$ and~\eqref{eq:paircol}. Thus $m=1,n=2$
and $c_k=a_k^2$. Set $A=a_k$. For $h=j-k$, the common divisor of
$A+h$ and $A^2+h$ divides $h(h+1)$. Since $u_j=1/2$, this forces
$h=-1$. Put $e=i-k$, so $e=1$ or $e=-2$.

In row $j$, the numbers $a_j=A-1$ and $c_j=(A-1)(A+1)$ have
equal orders at every odd prime of $a_j$. As $u_j>0$, some such
prime misses $b_j$. Thus the relation gives $p_j=-r_j$ and
$b_j^{-q_j/r_j}=A+1$. In particular every prime of $b_j$ divides
$A+1$. In row $i$ the weight $v_i=1$ exhausts the logarithmic
sizes of both $b_i$ and $c_i$. Some prime on just that pair has
order one in both, so $q_i=-r_i$. Hence
\[
 \frac{c_i}{b_i}=a_i^{-p_i/r_i}>1.
\]
A positive rational power of an integer, when rational, is an
integer by prime factorization. This ratio divides $c_i$ and is
supported on primes of $a_i$. Their gcd divides $e(e+1)=2$.
For $e=1$ this forces $A$ odd, and for $e=-2$ it forces $A$
even. In either case $v_2(A^2+e)=1$, so the ratio equals two.
Consequently $b_j=(A^2-e-2)/2$. For $e=-2$ it has no prime
factor in common with $A+1$. For $e=1$ it is odd and its common
prime factors with $A+1$ could only divide two. Both contradict
$b_j>1$ and its support restriction.
\end{proof}

\section{A dependent pair in the two smaller entries}

Suppose Theorem~\ref{md:all} fails.
\begin{lemma}[Reduction at the dependent smaller pair]\label{lem:smallpair}
Along a subsequence the first entry tends to infinity, and there
is a unique offset $k$ of dependence of the two smaller coordinates.
At each other offset the largest entry is a product of rational
powers of the two smaller ones. Moreover $\log b\gg\log c$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:smallpair}]
By Theorem~\ref{md:top} fix a row $k$ with $a_k,b_k$ dependent.
Along a sequence of distinct triples outside the two families we
can assume $a\to\infty$. Indeed the case $a=2$ is classified
in~\cite[Theorem~1.3]{BPV}, and for every fixed $a\ge3$ finiteness
follows from~\cite[Theorem~1.2]{BPV}. This is the ordered form
of~\cite[Theorem~5]{VZ}. As explained immediately after the
ordered statement, the exclusion of $a=8$ in the earlier
formulation concerned the possibility that another entry is $2$.

Apply~\eqref{md:abc} with $n=b$ and normalizing scale $\log b$.
At most one of $b,b+1,b+2$ can be a proper power, since two such
powers would give normalized log radical at most $1+1/2+1/3+o(1)$
as in Section~\ref{sec:pair}. Thus $k$ is unique. The same
observation applies to the largest column. Set
\[
 A=a+k=R^m,\qquad B=b+k=R^n,\qquad C=c+k.
\]
Here $R\ge2$ is integral, $1\le m<n$, $(m,n)=1$ and $w=n/m$.
Write $e,f$ for the two nonzero offsets in $\{-k,1-k,2-k\}$.
For $h=e,f$, the two smaller entries are independent, so
\begin{equation}\label{eq:shift}
 C+h=(A+h)^{u_h}(B+h)^{v_h}
\end{equation}
with rational exponents of numerators and denominators $O(T^2)$,
where $T=\log c$. This follows from the same two minors used
in Section~\ref{sec:full}. A zero exponent is permitted. At most
one $u_h$ can vanish, since that would make $C+h$ a proper power.
As each prime of $C+h$ divides $(A+h)(B+h)$, the normalized
radical inequality for $c$ gives
$2T-o(T)\le T+2\log A+2\log B+O(1)$. Thus $\log B\gg T$.
\end{proof}

\subsection{A lower bound on the smaller coordinate}
\begin{lemma}[Height and separation]\label{lem:height}
Under the assumptions of Lemma~\ref{lem:smallpair} one has
\begin{equation}\label{eq:largeA}
  T\ll (\log A)^3\log T .
\end{equation}
Moreover the exponents of $B$ obtained from the two equations
by replacing $A$ with $B^{1/w}$ and dropping the shifts coincide.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:height}]
Subtract the two logarithmic equations in~\eqref{eq:shift} and
replace $\log(B+h)$ and $\log(C+h)$ by $\log B$ and $\log C$.
As $\log B=w\log A$, this gives
\[
 \Lambda=u_e\log(A+e)-u_f\log(A+f)+(v_e-v_f)w\log A
          =O(T^2/B).
\]
The three integers involved are multiplicatively independent for
large $a$. Each has an odd prime factor unique to it, except
possibly one power of two. There cannot be two distinct large
powers of two in three consecutive positions. The odd primes force
the corresponding coefficients in any relation to vanish, then
the remaining coefficient vanishes too. Thus $\Lambda\ne0$.
Clear denominators at a cost at most a fixed power of $T$,
since $m,n=O(T)$. The linear form estimate of
Matveev~\cite[Corollary~2.3]{M}, also stated for integers
in~\cite[Theorem~D]{VZ}, gives
$\log|\Lambda|\ge -C_0 (\log A)^3\log T$ for an absolute $C_0>0$
in the unit-spacing case.
The logarithmic heights of the bases are $O(\log A)$, the logarithm
of the coefficient bound is $O(\log T)$ and the degree of the
ground field is one. Comparing with the upper bound proves
\eqref{eq:largeA}.

In particular $A$ grows faster than every fixed power of $T$.
Below, a quantity described as polynomially bounded has size
$O(T^d)$ for a fixed $d$. A nonzero rational with polynomially
bounded numerator and denominator has absolute value at least
$T^{-d'}$ for some fixed $d'$. We will use this observation
only after taking a bounded number of rational operations.

From~\eqref{eq:shift},
$\log C=(u_h/w+v_h)\log B+O(T^2/A)$. The two rational
coefficients of $\log B$ must agree exactly, by~\eqref{eq:largeA}.
Write
\[
  \rho=u_e/w+v_e=u_f/w+v_f,\qquad
  C=B^\rho\big(1+O(T^2/A)\big).
\]
Since $C>B$ and $\log B\gg T$, we have $1\le\rho=O(1)$,
where the lower bound uses rational separation once more.
\end{proof}
Pass to a subsequence with limits $x=\lim(\log A)/T$ and
$y=\lim(\log B)/T>0$.

\subsection{When the two smaller entries have comparable size}
\begin{lemma}[Exclusion of polynomially bounded ratios]\label{lem:boundedD}
The ratio $D=B/A$ grows faster than every fixed power of $T$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:boundedD}]
Put $D=B/A=R^{n-m}$. First suppose on a subsequence that $D$ is
polynomially bounded. Then $x=y>0$ and $m,n\to\infty$, since
$\log R\le\log D=O(\log T)$. The logarithms of the radicals of
$A$ and $B$ are $o(T)$. By~\eqref{md:abc}, for each $h=e,f$
both $A+h$ and $B+h$ have radical of logarithm $yT+o(T)$.
In either number the primes occurring at least twice have total
log weight $o(T)$, by subtracting the log radical from the log
of the number.

Choose $e$ with $|e|=1$. We have
$\gcd(R^m+e,R^n+e)\mid R^2-1$, since the two congruences imply
$R^{2m}=R^{2n}=1$ modulo the gcd and $(m,n)=1$.
Thus each of $A+e,B+e$ has a simple prime absent from the other.
Taking its order in~\eqref{eq:shift} shows that
$u_e=P$ and $v_e=Q$ are nonnegative integers, bounded by the
sizes of the entries since both smaller logarithms are asymptotic
to $yT$. Fix $P,Q$ on a subsequence. Necessarily $P+Q\ge2$
since $C>B$.

Substitute the equation at $e$ into the equation at $f$, divide
by $A^PB^Q=B^\rho$ and put $z=1/A$. The result is
\[
 L(z)=(1+fz)^{u_f}(1+fz/D)^{v_f},\quad
 L(Z)=(1+eZ)^P(1+eZ/D)^Q+(f-e)Z^{P+Q}/D^Q.
\]
The Taylor series of the logarithms of both sides at $Z=0$ must
agree through degree $P+Q+2$. Indeed each coefficient through
that fixed degree is rational with polynomially bounded numerator
and denominator. The remainder after any of these orders $j$
at $z$ is $O(T^{d_j}z^{j+1})$ for fixed $d_j$ by the series for
$\log(1+t)$, since the polynomial has constant coefficient one
and bounded coefficients. Successive division by $z^j$ and
\eqref{eq:largeA} force equality at every such order.
Consequently
\[
 \frac{L'(Z)}{L(Z)}=
  \frac{fu_f}{1+fZ}+\frac{fv_f/D}{1+fZ/D}
\]
identically. After clearing denominators the numerator has degree
at most $P+Q+1$ and vanishes to order at least $P+Q+2$.
Write $d=P+Q-\deg L\ge0$. Comparing the coefficients of $1/Z$
at infinity gives $u_f+v_f=P+Q-d$. If $d\ge1$, the relation
$u_f/w+v_f=P/w+Q$ gives $u_f=P-wd/(w-1)<0$ for large $T$,
since $w=1+(\log D)/(\log A)\to1$. This contradicts the
logarithmic derivative identity. Indeed its residue at $-1/f$
equals $u_f$ because $D>1$, while the logarithmic derivative of
a polynomial has nonnegative residue there. Thus $d=0$ and
$u_f+v_f=P+Q$.
Together with $u_f/w+v_f=P/w+Q$ and $w>1$, it follows that
$u_f=P,v_f=Q$. The coefficient of $Z$ now gives
$(e-f)(P+Q/D)=0$, which is impossible.
\end{proof}

\subsection{Separated smaller entries}
\begin{lemma}[The second coefficient]\label{lem:balance}
One has $eu_e=fu_f=K\ne0$ and the balance
\eqref{eq:balance}. In particular $x>0$ and $n$ stays bounded.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:balance}]
By Lemma~\ref{lem:boundedD} the ratio $D$ grows faster than
every power of $T$. Subtract the two exact logarithmic equations
after dividing each side by $B^\rho$. Multiplication by $A$
shows that $eu_e-fu_f=O(T^2/A+T^2/D)$, hence
\[
 eu_e=fu_f=K\ne0.
\]
The nonvanishing follows since two zero exponents would give two
proper powers in the last column. We also have
$ev_e-fv_f=(e-f)\rho$. Expanding a second time, then dividing
by $e-f$, gives
\begin{equation}\label{eq:balance}
 -\frac{K}{2A^2}+\frac{\rho}{B}
  =\frac{1}{C}+O\big(T^2(A^{-3}+B^{-2})\big).
\end{equation}
Indeed the quadratic terms from $A$ have coefficient
$-(e^2u_e-f^2u_f)/2=-(e-f)K/2$. The left side comes from
the two smaller coordinates, while $\log((C+e)/(C+f))$
supplies the right side.

If $x=0$ then $B/A^2$ grows exponentially. Multiplying
\eqref{eq:balance} by $A^2$ gives
$K=O(A^2/B+T^2/A+T^2/D^2)$, which is smaller than every
inverse power of $T$ by \eqref{eq:largeA}. This contradicts
rational separation.
Suppose $n\to\infty$ and $x>0$. As $\log R=o(T)$,
the two shifted radicals of each smaller column again exhaust its
logarithmic size. Choose $|e|=1$. As before, $u_e,v_e$ are fixed
nonnegative integers with $u_e+v_e\ge2$. If $x=y$ then
$w\to1$, $\rho\to u_e+v_e\ge2$, and $B/A^2\to0$
exponentially. Multiplying~\eqref{eq:balance} by $B$ gives
a contradiction, since $B/C\to0$. If $x<y$, some simple prime
of $B+f$ misses $A+f$, whose log size is only $xT+o(T)$.
Then $v_f$ is a nonnegative integer. It is bounded since
$u_f=eu_e/f$ is fixed and $\rho$ is bounded. Fixing $v_f$ gives
$w=(u_e-u_f)/(v_f-v_e)$ fixed, contrary to $n\to\infty$
in lowest terms.
\end{proof}

\subsection{Fixed exponents in the smaller pair}
\begin{lemma}[The only possible exponent ratio]\label{lem:square}
If $m,n$ are fixed along the sequence of Lemma~\ref{lem:balance},
then $w=n/m=2$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:square}]
Take $m,n$ fixed. If $w>2$, multiplication of~\eqref{eq:balance}
by $A^2$ contradicts rational separation for $K$.
If $1<w<2$, multiplication by $B$ gives
$\rho-B/C=O(T^2(A^{w-2}+B^{-1}))$. Thus $\rho=1$ exactly.
Here $n\ge3$ and $m\ge2$.

For $h=e,f$, the radical of $B+h$ has logarithm at least
$(1-1/n)\log B-o(T)$ by applying~\eqref{md:abc} to the
middle column and using $\operatorname{rad}(B)\le R$.
The gcd of $A+h$ and $B+h$ has log size at most $\log R+O(1)$.
For $|h|=2$ it divides $|(-h)^m-(-h)^n|$. For $|h|=1$
use integers $l,d$ with $lm+dn=1$ to obtain
$R\equiv(-h)^{l+d}$ modulo the gcd.
Consequently the log weight of primes of $B+h$ absent from $A+h$
is at least $(1-2/n)\log B-o(T)$. Some such prime has bounded
positive order in $B+h$ and bounded order in $C+h$, by summing
both logarithms. Hence $v_h$ is among finitely many rational
numbers. Fix it and $u_h=w(1-v_h)$ for each $h$.

Over the positive real axis near infinity consider
$F_h(X)=(X^m+h)^{u_h}(X^n+h)^{v_h}$.
These are algebraic functions with convergent Laurent expansions
of leading term $X^n$, using $mu_h+nv_h=n$.
As $F_e(R)-F_f(R)=e-f$ for unbounded integers $R$, uniqueness
of power series at $1/X=0$ gives an identity. Each function is
rational over $\mathbb C(X)$. Indeed each of its conjugates is a
root of unity times itself by clearing exponents. Applying a
common automorphism to the identity, then comparing its nonconstant
and constant parts, forces both roots of unity to be one.
At a root of $X^n+h$ which is not a root of $X^m+h$, the order
of $F_h$ is $v_h$, hence an integer. Also $X^m+h$ has a root
outside the roots of $X^n+h$, since at most one root is common
by coprimality and $m\ge2$. Thus $u_h$ is integral as well.
Neither integer can be negative, since $F_h(R)=C+h$ is integral
at infinitely many integers. In detail, an integer power quotient
belongs to $\mathbb Q(X)$, and polynomial division writes it as
a polynomial with fixed denominator plus a proper rational function
tending to zero. Integral values force this remainder to vanish
infinitely often and hence identically. Finally $u_h\ne0$ and
$mu_h+nv_h=n$ would imply $v_h=0$ and $m\mid n$, impossible.
\end{proof}

\subsection{The square case}
\begin{proof}[Proof of Theorem~\ref{md:all}]
By Lemmas~\ref{lem:balance} and~\ref{lem:square} we may take $m=1,n=2,B=A^2$ and
$v_h=\rho-K/(2h)$. We have
\begin{equation}\label{eq:square}
 \rho-K/2=B/C+O(T^2/A).
\end{equation}
If $k=2$ choose $f=-2$. To determine $v_f$, it suffices to find a prime of bounded order. The preceding radical estimate
for $B+f$ gives log weight at least $(\log B)/2-o(T)$ and the
gcd divides two. Thus $v_f$ takes finitely many nonnegative
rational values. If $K<0$, (\ref{eq:square}) contradicts
$\rho\ge1$ and $B/C<1$ by rational separation. If $K>0$,
then $u_f=-K/2<0$. This forces $A-2$ to be a power of two
and $v_2(B-2)=1$. Indeed an odd prime divisor of $A-2$ would
miss $B-2$ and have negative order in $C-2$. At two we get
$0\le -K v_2(A-2)/2+v_f$, hence $K=O(1/\log A)$. Since $v_f=\rho+K/4$
is fixed, (\ref{eq:square}) would give $v_f\le1$ in the limit,
whereas $v_f>1$ throughout.

If $k=1$ let $e=1,f=-1$. The ratio of the two equations
simplifies exactly to
\[
 \frac{C+1}{C-1}=\left(\frac{B+1}{B-1}\right)^{v_e}.
\]
Indeed $(A+1)(A-1)=B-1$. Thus $0<v_e<1$, and the same radical
estimate with $\gcd(A+1,B+1)\le2$ fixes $v_e$ on a subsequence.
By~\eqref{eq:square} we have $B/C\to v_e$. Also
$u_e=2(\rho-v_e)\ge2(1-v_e)>0$, and
$v_f=2\rho-v_e>1$. Substitution of $u_f=-K$ gives
\[
 C-1=(A-1)^{-K}(A^2-1)^{v_f}
     =(A-1)^{v_e}(A+1)^{v_f},
\]
since $v_f-K=v_e$. Therefore every prime of $A+1$ other than
two divides both $C+1$ and $C-1$, an impossibility. If $A+1$
is a power of two, its order tends to infinity and $v_2(A-1)=1$.
The formulas for $C+1$ and $C-1$ then force both to have
unbounded order at two, again impossible.

Finally $k=0$ gives $e=1,f=2$. For $h=1,2$,
$\gcd(A+h,A^2+h)$ divides $h(h+1)$ by reduction modulo $A+h$.
Both gcds therefore divide six,
so both $v_e,v_f$ are fixed on a subsequence. Then $K,\rho$
are fixed. If $\rho=1$, we have $C/B\to1$ and~\eqref{eq:square}
would imply $K=0$. Thus $\rho>1$, and~\eqref{eq:square} gives
$K=2\rho$. Now $v_e=0$ and $v_f=\rho/2$, so the difference
between the two equations is
\[
 1=\big((A+2)^2(A^2+2)\big)^{\rho/2}
          -\big((A+1)^4\big)^{\rho/2}
    \sim 2\rho A^{2\rho-3}.
\]
Indeed the bases differ by $4A+7$, and both are asymptotic
to $A^4$. A constant limit one would require $2\rho=3$ and
then the limit is three.
\end{proof}

\section{Three arbitrary fixed shifts}\label{sec:spacing}
After translating all the entries by the first offset, write the
offsets as $0,s,t$ with fixed integers $0<s<t$. Call $(a,b)$ exceptional if at least two of the
three pairs $(a+i,b+i)$ are dependent.
\begin{lemma}[Bound for exceptional pairs]\label{lem:paircut}
Let $K\ge1$ be an admissible constant in the integer $abc$
inequality at $\epsilon=1/10$. There are only finitely many
exceptional pairs for fixed offsets.

If $e<f$ are offsets of dependence of the smaller pair, then
\begin{equation}\label{md:paircut}
                   b+f\le K^{12}(f-e)^{126/5}.
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:paircut}]
Indeed if both larger entries are squares, the difference of
their square roots is at least one, giving $b+f\le(f-e)^2$.
Otherwise put $Z=b+f$ and $\Delta=f-e$. The radical of
$Z(Z-\Delta)$ is at most $Z^{5/6}$. Dividing the sum
$(Z-\Delta)+\Delta=Z$ by its gcd, which is at most $\Delta$,
gives $Z\le K\Delta^{21/10}Z^{11/12}$, as required.
\end{proof}

For each exceptional pair there are infinitely many choices of
$c$. If $j$ is the remaining offset one can take $c+j=(a+j)^v$
with $v$ sufficiently large. If all pairs are dependent, every
$c>b$ works.

\begin{theorem}\label{md:step}
Assume rational $abc$. Fix any integers $0<s<t$. Only finitely
many triples $1<a<b<c$ have all three shifted rows dependent at
$0,s,t$ and $(a,b)$ nonexceptional, subject, when $(s,t)=(1,2)$,
to excluding $(2,2^v-2,2^{2v}-2^{v+1})$ for $v\ge3$.
\end{theorem}

\subsection{Independent smaller pairs}
\begin{lemma}[Independent smaller pairs at arbitrary offsets]\label{lem:spind}
Under rational $abc$ only finitely many triples as in
Theorem~\ref{md:step} have independent smaller pairs in every row.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:spind}]
Suppose that all three smaller pairs are independent along an
infinite sequence of distinct triples. Lemma~\ref{md:manyrad} below,
proved independently by a polynomial construction, gives
\eqref{md:abc} for these offsets. Repeated primes within a
column divide $st(t-s)$. All the support estimates, the small-ratio
argument with no mixed row and the reduction with one mixed row
through $UV=1$ and $1+e+V(1+f)=0$ therefore apply. In the last
identity $e,f$ are the two nonzero offsets relative to the mixed
row, $A,B$ are the two smaller entries there and
$U=(B-1)/(A+e)$. The identity excludes either
offset being $-1$, since otherwise both would be $-1$.
Here $V=-(1+e)/(1+f)$ and $U=1/V$ are fixed positive rationals.
At offset $e$ the three entries are
\[
            A+e,\qquad U(A+e)+1+e,\qquad (A+e)(UA+1).
\]
If $Ue=1$, positivity of $U$ and $U=-(1+f)/(1+e)$
give $e(2+f)=-1$, whence $e=1$, $U=1$. The last entry is
then the square of the first, impossible in a full row.
Otherwise, after clearing fixed denominators, the first entry
has bounded gcd with the middle entry and with $UA+1$ since
$1+e\ne0$ and $1-Ue\ne0$. The positive weight on the outside
pair provides primes away from these fixed factors. Thus
$p_j=-r_j$ at this offset. The relation makes $UA+1$ dependent
with $B+e=UA+1+e(U+1)$. These are positive unbounded quantities
with fixed nonzero difference and ratio tending to one. The former
is an integer since it is a rational power of the latter with
positive exponent. Distinct dependent integers greater than one
have ratio in one direction at least two. This excludes the last
one-mixed-row case.

The two fixed independent vectors and the rational direction now
follow as before. In Section~\ref{sec:second} replace $\Delta^2$ by
\[
 \mathcal D(g)=\frac{2}{t-s}
        \left(\frac{g_t-g_0}{t}-\frac{g_s-g_0}{s}\right).
\]
This kills affine functions and sends the square of the offset
to two. Rational separation applies since the denominators $s,t$
are fixed. Thus the first nontrivial terms remain
$-1/a^2+2L/b$ and the limiting right side in the equal-size case
remains one. Both contradictions persist.

For a pair involving the largest entry, the argument of
Section~\ref{sec:pair} through the determination of the two
unmixed weights is unchanged until a specific offset is needed.
Two large squares cannot differ by at most $t$. In the mixed
case with $2x\le y$, the pair offset is an endpoint since the
affine function has positive values at both other offsets.
One relative offset therefore has absolute value at least two,
giving the same nonzero constant gcd obstruction.

In the unmixed case $c_k=A^2$ and $u_j>0$ force $j-k=-1$
as before. Put $e=i-k\ne0,-1$. The same outside pair at $j$
and simple prime at $i$ give
\[
    b_j^{-q_j/r_j}=A+1,\qquad
    M=c_i/b_i=(A+e)^{-p_i/r_i}\in\mathbb Z_{>1}.
\]
Every prime of $A+e$ divides $M$ and $c_i=A^2+e$, hence divides
the fixed nonzero integer $e(e+1)$. Also $\log M=o(T)$ since
$\log b_i=T+o(T)$. From
\[
         M b_j=A^2+e-M(e+1)
\]
all common primes of $A+1$ and $b_j$ divide $(e+1)(1-M)\ne0$.
The first identity implies every prime of $A+1$ is such a
prime. Thus both $A+1$ and $A+e$ have log radical $o(T)$, a
contradiction to $abc$ at their difference if $e\ne1$.
For $e=1$, $\gcd(A+1,A^2+1)$ divides two and $v_2(A^2+1)\le1$,
so $M=2$ and $A$ is odd. Then $b_j=(A^2-3)/2$ is odd and
has no common prime with $A+1$, also impossible. This finishes
the case of independent smaller pairs.
\end{proof}

\subsection{A single smaller pair, with unbounded first entry}
\begin{lemma}[Boundedness of the first entry]\label{lem:spbound}
Under rational $abc$ the first entry of the triples in
Theorem~\ref{md:step} with a single dependent smaller pair is bounded.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:spbound}]
Fix the unique offset $k$ of dependence of the two smaller
entries. Use $A=R^m$, $B=R^n$, $C=c+k$, $w=n/m$ and distinct
nonzero offsets $e,f$ relative to $k$, as in \eqref{eq:shift}.
In this subsection assume $A\to\infty$. We have $\log B\gg T$
by the same radical estimate. For large $A$, the three numbers
$A,A+e,A+f$ are multiplicatively independent. Indeed, at most one
can have all its prime factors dividing $st(t-s)$, by $abc$ applied
to a bounded nonzero difference. Each of the others has a prime
unique to it. Thus the proof of \eqref{eq:largeA} yields the same
bound and defines $\rho$ as before.

When $D=B/A$ is polynomially bounded, $n\to\infty$ and
\[
        \gcd(A+h,B+h)\mid |h|(D-1),\qquad h=e,f.
\]
The gcd therefore has log size $o(T)$. Both smaller columns have
simple primes in each shifted entry away from the other column,
by \eqref{md:abc}. This replaces the use of $|e|=1$ in the
comparable-size case. The polynomial $L$ and the logarithmic
derivative proof there use only that $e,f$ are distinct and
nonzero, giving a contradiction.

Take $D$ larger than every fixed power of $T$ along a subsequence.
We have $K=eu_e=fu_f\ne0$ and \eqref{eq:balance}, with exactly
the derivation above. The case $x=0$ is excluded as there.
In fact $\rho=1$ is impossible here for \emph{any} $m,n$.
For then $C/B=1+O(T^2/A)$, and multiplying \eqref{eq:balance}
by $A^2$ would give $K=O(T^2(1/A+1/D+1/D^2))$,
contradicting rational separation.

Suppose $n\to\infty$, $x>0$. If $x=y$ the preceding gcd bound
still has log size $o(T)$, now because $\log D=o(T)$.
One row therefore has $u_e,v_e$ fixed nonnegative integers with
sum at least two. Thus $\rho\to u_e+v_e\ge2$, and multiplication
of \eqref{eq:balance} by $B$ gives the previous contradiction.
If $x<y$, each $B+h$ has simple primes absent from $A+h$,
since $\log\operatorname{rad}(B)=o(T)$ and the two shifted
entries exhaust their logarithmic sizes. Both $v_e,v_f$ are
nonnegative integers. They are bounded because outside $A+h$ the simple
primes have total log weight at least $(y-x-o(1))T$, and their
contribution in $C+h$ is multiplied by $v_h$. Fix these integers.
The equations
\[
           v_h=\rho-\kappa/h,\qquad \kappa=K/w\ne0
\]
then fix both $\rho$ and $\kappa$. In particular $\rho>1$.
Since $w\to y/x$, $K$ stays bounded away from zero. Multiplying
\eqref{eq:balance} by $A^2$ and using $B/C=O(B^{1-\rho})$
gives
\[
  K/2=(A^2/B)(\rho+O(B^{1-\rho}))+O(T^2(1/A+1/D^2)).
\]
Here $D$ grows exponentially in $T$. Thus $A^2/B$ stays in a
compact positive interval, $K>0$, and
$K(B/A^2)=2\rho+O(\exp(-\eta T))$ for some $\eta>0$.
But $B/A^2=R^{n-2m}$ is an integer or the reciprocal of one,
so takes only finitely many values there. Fixing it forces
$w=K/\kappa$ to be fixed by rational separation, impossible for
$n\to\infty$ in lowest terms.

For fixed $m,n$, the cases $w>2$ and $1<w<2$ follow immediately
from \eqref{eq:balance}. The first forces $K$ to be smaller than
every inverse power of $T$, the second forces $\rho=1$.
For $w=2$ the gcd at each offset $h\ne -1$ divides
$|h(h+1)|\ne0$. The radical estimate for $B+h$ supplies
bounded-order primes outside this gcd, fixing $v_h$ on a
subsequence as in the square case above. This fixes $K,\rho$
if neither offset is $-1$.

If one offset is $-1$ and the other is $1$, the exact ratio
argument of the preceding square case applies without change.
In the remaining case involving $-1$, write the offsets as $-1$ and $h$ with $|h|\ge2$.
Now $v_h$ is fixed and $K=2h(\rho-v_h)$. The identities become
\[
 \begin{split}
 C+h&=(A+h)^{2(\rho-v_h)}(A^2+h)^{v_h},\\
 C-1&=(A-1)^{\rho-K/2}(A+1)^{\rho+K/2}.
 \end{split}
\]
No odd prime divides both $A-1$ and $A+1$. At least one of $A-1,A+1$ has positive limiting
normalized log radical on a subsequence by \eqref{md:twoabc}
and $\log A\gg T$. A prime counted
there away from two has bounded order in that base and in
$C-1$, by comparing the two logarithmic sizes. Hence one of
$\rho\pm h(\rho-v_h)$ takes finitely many rational values on
this subsequence. Both have nonzero slope in $\rho$, so we may
fix $\rho$.

In all cases still under consideration $K,\rho$ are fixed,
and $\rho>1$ gives $B/C\to0$. Thus $K=2\rho$ by
\eqref{eq:square}. Write $q=2\rho>2$. The functions
\[
 F_h(X)=(X+h)^{q/h}(X^2+h)^{(q-q/h)/2},\qquad h=e,f,
\]
satisfy $F_e-F_f=e-f$ by analytic continuation at infinity,
using their common leading factor $X^q$ (or by a local parameter
clearing its denominator). The conjugation argument in the
fixed-exponent case makes them rational. For $h\ne-1$ the
two factors have disjoint simple zeros, so their exponents are
integers, nonnegative by polynomial division and integrality
on the sequence. At least one such $h$ exists, giving $q$
integral and $h>0$ for each $h\ne-1$. For $h=-1$ the two factors
simplify to $(X+1)^q$.
Expanding $\log(F_h/X^q)$ through order three gives
\[
 q/X-q/(2X^2)+qh^2/(3X^3)+O(X^{-4}).
\]
The squares $e^2,f^2$ differ, since the only remaining possible
negative offset is $-1$ and the pair $\{-1,1\}$ was treated
separately. Exponentiation now yields
$F_e-F_f\sim q(e^2-f^2)X^{q-3}/3$. A constant difference
requires $q=3$ and $e+f=1$. This would force the offsets
$-1,2$, but then $q/2$ is not integral.
\end{proof}

\subsection{A single smaller pair, with bounded first entry}
\begin{proof}[Proof of Theorem~\ref{md:step}]
Suppose an infinite sequence survives. By Lemmas~\ref{lem:spind}
and~\ref{lem:spbound}, fix its unique smaller-pair offset $k$ and
use $A,B,C,e,f$ as in \eqref{eq:shift}.
Fix $A$. If $B$ is bounded, fix it too. Then $C+e,C+f$ are
supported on a fixed set of primes by \eqref{eq:shift}, contrary to
$abc$ at their difference. Hence $B\to\infty$ and still
$\log B\gg T$. The prime support of $B$ is fixed inside that of
$A$. Thus the radicals of both $B+h$ exhaust their log sizes, and
simple primes outside $A+h$ show that $v_h$ are bounded
nonnegative integers. Fix both on a subsequence.

Consider the linear form $\Lambda$ from the proof of
\eqref{eq:largeA}. Its three bases are now fixed and may be dependent. For the
estimate it suffices that the linear form itself be nonzero.
In that case
Matveev's bound after clearing the denominators gives
$|\Lambda|\gg T^{-O(1)}$, contradicting $O(T^2/B)$.
Thus $\Lambda=0$. Exponentiating the remaining equality gives
\[
 \frac{C+e}{C+f}
   =W(B),\qquad W(X)=\frac{(1+e/X)^{v_e}}{(1+f/X)^{v_f}} .
\]
As $W(B)\ne1$, $C=G(B)$ for a fixed rational function
$G=(e-fW)/(W-1)$ over $\mathbb Q$. Integrality on infinitely
many unbounded integers makes $G$ a polynomial by division.

Every prime of $C+h$ outside a fixed set divides $B+h$. It follows
that
\[
             G(X)+h=D_0 X^{r_h}(X+h)^{t_h},
 \qquad r_h,t_h\ge0 ,
\]
where $D_0>0$ is the common leading coefficient. Indeed any
other irreducible factor $Q\in\mathbb Z[X]$ would have
$Q(0)Q(-h)\ne0$. Since $\gcd(Q(B),B+h)$ divides $|Q(-h)|$,
$Q(B)$ is supported on a fixed set. Applying $abc$ to
$Q(B)-Q(0)=B\,Q_1(B)$ is impossible: the height has logarithm
$(\deg Q+o(1))\log B$, the gcd is bounded by $|Q(0)|$ and the
radical costs at most $(\deg Q-1+o(1))\log B$.

Write $q=\deg G\ge1$. The two polynomials $G+e,G+f$ are coprime
and have at most three distinct zeros together. Their multiple
zeros contribute at least $2q-3$ to the degree $q-1$ of $G'$.
Hence $q\le2$. At degree one, if the zeros are $-e,-f$ then
$G=X$, impossible. Otherwise interchange the offsets so
$G+e=D_0 X$, $G+f=D_0(X+f)$. Now $D_0=1-e/f>1$ since
$C>B$ and $e\ne0$ (equality to one is excluded). Thus $e,f$ have opposite
signs. A prime of each $B+h$ outside any fixed set forces
$v_e=0,v_f=1$ in the two identities. Therefore $A+f$ is
multiplicatively dependent with $D_0$, and $A+e$ with $D_0B$.
Comparing two $B$-values shows that $A+e$ is dependent with
$A$, since their quotient is a nonzero rational power of $A$.
Hence $D_0$ also belongs to the rational multiplicative span
of $A$. There is a primitive integer base $g\ge2$ with
$A+f=g^i$, $A+e=g^j$, $A=g^\ell$ and $D_0=g^u$ for positive
integers $i,j,\ell,u$. Here primitivity means that the gcd of
the prime orders of $g$ is one, so any rational power of $g$
that is rational has integral exponent. But
\[
             D_0=\frac{g^i-g^j}{g^i-g^\ell}
\]
has nonpositive valuation at every prime of $g$:
$\ell$ lies between $i,j$, hence
$\min(i,j)\le\min(i,\ell)$. This is impossible.

At degree two one polynomial has a double zero, the other two
simple zeros. The double zero cannot be zero because the other
polynomial could then use only one zero. Interchanging offsets
gives $G+e=D_0(X+e)^2$, $G+f=D_0 X(X+f)$. Comparing coefficients
yields $f=2e$ and $D_0=-1/e$, so with $d=-e>0$ we have $D_0=1/d$.
Again the primes of $B+h$ outside the fixed support give
$v_e=2,v_f=1$. Thus $A-2d$ is dependent
with $B/d$ for all these $B$. If $d>1$, also $A-d$ is dependent
with $d$. Comparing
two $B$-values as above shows that $A$, $A-2d$ and $d$ are
powers of the same primitive integer base. So is $A-d$.
Three distinct positive powers of the same integer base cannot
form an arithmetic progression since the largest is at least twice
the middle one.
Finally $d=1$ forces consecutive offsets and $k=2$. Now $A-2$
and $A$ are dependent. Writing them as $g^i,g^j$ gives
$g^i(g^{j-i}-1)=2$, whence $A=4$ and $B=2^v$ with $v\ge3$.
Since $C-1=(B-1)^2$, this is exactly the excluded family.
\end{proof}

\subsection{Counting without pairwise independence}\label{sec:paircounts}

For the same $J$ as in the introduction, let $D_J(H)$ count
$1<a<b<c\le H$ with every row dependent, allowing pair dependence.
Write $\mathcal E_i(J)$ for the set of pairs $1<a<b$ for which
\emph{exactly} $i$ of the pairs $(a+h,b+h)$, $h\in J$, are
independent. If $|J|\ge3$, the sets $\mathcal E_0(J)$ and
$\mathcal E_1(J)$ are finite under $abc$ by the two-power argument
at the beginning of Section~\ref{sec:spacing}.

\begin{theorem}[Counting all dependent triples]\label{md:allcounts}
Assume rational $abc$. Let $J$ be any finite set of nonnegative
integers containing $0$, with $|J|\ge3$. For some $\eta=\eta_J>0$
and $L=\log H$,
\[
 D_J(H)=|\mathcal E_0(J)|H+\beta_J L^2+\gamma_J L
                          +O_J(L^{1-\eta}).
\]
For a pair in $\mathcal E_1(J)$ let $h$ be its unique independent
offset. In the rational span of the two prime valuation vectors
of $a+h,b+h$, take the lattice of all integral vectors and its
cone of coordinatewise nonnegative vectors. Let $U,V$ be the
integers corresponding to the primitive lattice generators of the
two boundary rays, and let $I$ be the index of their span over
$\mathbb Z$ in that lattice. Then
\[
 \begin{aligned}
 \beta_J&=\sum_{\mathcal E_1(J)} \frac{I}{2\log U\log V},\\
 \gamma_J&=\sum_{\mathcal E_1(J)}
       \left(\frac{1}{2\log U}+\frac{1}{2\log V}\right)
       +\frac{\mathbf 1_{J=\{0,1,2\}}}{2\log 2}.
 \end{aligned}
\]
Outside the case $J=\{0,1,2\}$ there are infinitely many triples
if and only if some pair is dependent at all but at most one offset.
In particular, for $J\ne\{0,1,2\}$ the count is bounded when
both sets of pairs are empty.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{md:allcounts}]
First suppose $J\ne\{0,1,2\}$. Apply Theorem~\ref{md:step} to
zero, any intermediate offset and the largest offset, which is
at least three. Apart from finitely many triples, $(a,b)$ must
belong to a fixed finite set of exceptional pairs. For each
fixed pair, two independent offsets $e,f$ would force $c+e,c+f$
to be supported on the primes of
$(a+e)(b+e)(a+f)(b+f)$. By \eqref{md:twoabc} this gives only
finitely many $c$. Thus all but finitely many triples are
accounted for by $\mathcal E_0(J)$ and $\mathcal E_1(J)$.

For $J=\{0,1,2\}$, Theorem~\ref{md:all} gives the same conclusion
upon adding the second family of the introduction. Indeed $(2,8)$
belongs to $\mathcal E_1(J)$, and no other pair can lie in the
two sets. Any such pair would give infinitely many $c$ with
$a,b$ fixed, whereas the second family gives at most one $c$
for each $b$. This family is disjoint from $(a,b)=(2,8)$ and
contributes $L/(2\log 2)+O(1)$ since its last coordinate is
$2^{2v}(1-2^{1-v})$ for $v\ge3$.

Each pair in $\mathcal E_0(J)$ contributes $H+O_J(1)$. For a pair
in $\mathcal E_1(J)$ write $S$ for the primes of $(a+h)(b+h)$,
and $\nu(n)$ for the vector of orders at these primes. The
nonzero exponent of $c+h$ in any relation shows that $c+h$ is
supported on $S$. Conversely, for such an integer the condition
is exactly
\[
 \nu(c+h)\in\mathcal L
  :=\big(\mathbb Q\nu(a+h)+\mathbb Q\nu(b+h)\big)\cap\mathbb Z^{S}.
\]
The real span intersects the nonnegative orthant in a pointed
two-dimensional rational cone, since it contains two independent
nonnegative vectors. Its two primitive boundary vectors
$\mathbf u,\mathbf v$ give $U,V>1$ by prime factorization.
They are independent, so $a_0=\log U$, $b_0=\log V$ have
irrational ratio.

Each coset of $\mathbb Z\mathbf u+\mathbb Z\mathbf v$ has a
unique representative $\alpha\mathbf u+\beta\mathbf v$ with
$0\le\alpha,\beta<1$. The cone in that coset is obtained by
adding $m\mathbf u+n\mathbf v$ with $m,n\ge0$ integers. The
$\alpha$ coordinates of these representatives run once through
$0,1/I,\ldots,(I-1)/I$, and likewise for $\beta$. Indeed the
projection to either coordinate modulo one is injective on
the quotient by primitivity of the other generator, and its
image is a subgroup of $\mathbb R/\mathbb Z$ of order $I$.

We record the elementary estimate used to count each coset.
For $Y\to\infty$ and some $\eta>0$ depending on $U,V$,
\begin{equation}\label{md:triangle}
 \#\{m,n\in\mathbb Z_{\ge0}:a_0m+b_0n\le Y\}
 =\frac{Y^2}{2a_0b_0}+
 \left(\frac{1}{2a_0}+\frac{1}{2b_0}\right)Y+O(Y^{1-\eta}).
\end{equation}
To prove it put $\theta=a_0/b_0$ and $N=\lfloor Y/a_0\rfloor+1$.
Matveev's estimate~\cite[Corollary~2.3]{M} applied to
$q\log U-p\log V$ gives $|q\theta-p|\gg q^{-C}$ for $q\ge1$
and $|p|\le(1+\theta)q$, for a fixed $C\ge1$. Take
$Q=\lfloor\sqrt N\rfloor$. By the pigeonhole principle applied
to the first $Q+1$ multiples of $\theta$ modulo one, there are
coprime $p,q$ with $1\le q\le Q$, $|q\theta-p|\le1/Q$.
Thus $q\gg Q^{1/C}$. In any block of $q$ consecutive terms the
fractional parts $\{z-m\theta\}$, for any real $z$, differ on the
circle from a translated grid of mesh $1/q$ by at most $1/Q$,
by using the true initial phase and step $-p/q$. At most
$O(1+q/Q)$ grid points are within $1/Q$ of the discontinuity of
the fractional part. The block sum is therefore
$q/2+O(1+q/Q)$. With the last partial block this gives
\[
 \sum_{m=0}^{N-1}\{z-m\theta\}=N/2+O(N/q+N/Q+q).
\]
Summing $\lfloor(Y-a_0m)/b_0\rfloor+1$ for these $m$ gives
$NY/b_0-a_0N(N-1)/(2b_0)+N/2+O(N^{1-1/(2C)})$.
Substitution of $N=Y/a_0+O(1)$ proves \eqref{md:triangle}.

Apply \eqref{md:triangle} with
$Y=\log(H+h)-\alpha a_0-\beta b_0$ and discard $O_J(1)$ values
with $c\le b$. The replacement of $\log(H+h)$ by $L$ in the
main terms costs $O_J(L/H)$. Summing over the $I$ cosets and
using $\sum\alpha=\sum\beta=(I-1)/2$ gives exactly the two
claimed coefficients for the pair. Take the minimum of the
finitely many exponents $\eta$, or take $\eta=1$ if the sum
is empty. For the consecutive case the independent offset is
$2$, and the vectors for $4,10$ span the full rational plane
on the primes $2,5$. Thus $I=1$, $U=2$, $V=5$, which gives the
formula in the introduction. In particular both boundary rays
are included, as is necessary when pair dependence is allowed.
\end{proof}

Given $K$ as in \eqref{md:paircut}, a finite search with
$b\le K^{12}(\max J)^{126/5}$ suffices for both sets
$\mathcal E_i(J)$, $i=0,1$. Rational row reduction on the
valuation vectors and integer lattice operations then determine
$U,V,I$. This is a bound for finding the coefficients. The
exceptional triples contributing to the error have not been
bounded effectively here.

\begin{corollary}[Offsets in a short interval]\label{md:four}
Assume rational $abc$. If $J$ contains four distinct offsets
in an interval of length $100$, then $D_J(H)=O_J(1)$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{md:four}]
For $1\le d\le100$, Vukusic and Ziegler~\cite[Theorem~3]{VZ}
give exactly the following possible gaps $d$ for simultaneous
dependence of $(u,v)$ and $(u+d,v+d)$, $1<u<v$, with a unique
pair at each gap. The pairs are identified by direct substitution.
\[
\begin{array}{c|rrrrrrrr}
 d&1&3&4&5&9&10&13&89\\\hline
 u&2&5&2&3&6&3&3&2\\
 v&8&125&32&27&216&2187&243&8192\\
 v-u&6&120&30&24&210&2184&240&8190
\end{array}
\]
The last row has distinct entries. A smaller pair dependent at
three offsets in the interval would give the same difference
$b-a$ at two distinct gaps measured from the first of those
offsets. Thus a smaller pair is independent in at least two of
the four rows, and the finiteness assertion in the proof of
Theorem~\ref{md:allcounts} applies.
\end{proof}

\section{Arbitrary offsets in higher dimension}\label{sec:many}
The next bound applies in any dimension and requires no restriction
on the spacings of the fixed offsets. It concerns relations in
which the largest coordinate actually occurs. The radical estimate
is the split polynomial case of the classical consequence of
$abc$ for binary forms, applied with the point at infinity
included. See Langevin~\cite{Langevin}. We give the short
construction for rational roots to identify the exact coefficient
used in the tuple argument.

\begin{lemma}\label{md:manyrad}
Assume rational $abc$. For distinct fixed integers
$h_1,\ldots,h_k$ with $k\ge2$ and positive coprime integers $u,v$
such that $u+h_jv\ne0$, put $M=\max(u,v)$. As $M\to\infty$,
\[
 \log\operatorname{rad}\!\left(v\prod_{j=1}^k|u+h_jv|\right)
             \ge(k-1-o(1))\log M .
\]
In particular one may take $v=1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{md:manyrad}]
Construct a polynomial over $\mathbb Q$ mapping all $-h_j$ to
$\{0,1\}$ with finite critical values in $\{0,1\}$. Start with
an affine map sending the least and greatest of these points to
$0,1$. While an interior rational image $r=m/(m+n)$ remains,
$m,n>0$, compose on the left with
\[
               X^m(1-X)^n/(r^m(1-r)^n).
\]
It maps $[0,1]$ into itself and sends $0,1$ to zero and $r$ to
one. Its only finite critical values are among $0,1$, by
differentiation. The number of images strictly decreases, proving
termination. Write $P$ for the resulting polynomial of degree $D$.
The polynomial $P(P-1)$ has exactly $D+1$ distinct geometric roots.
Indeed its excess multiplicity is the degree $D-1$ of $P'$, since
every critical point lies above zero or one. Its squarefree part
is a constant times $\prod_j(X+h_j)$ times a polynomial of degree
$D+1-k$.

Choose an integer $b>0$ so that $F(U,V)=bV^DP(U/V)$ has
integer coefficients. Apply $abc$ to
\[
 F(u,v)+\big(bv^D-F(u,v)\big)=bv^D,
\]
rearranging signs and dividing out the common divisor. A zero
term occurs for only finitely many primitive pairs, since $u/v$
would be one of a fixed finite set of roots. The common divisor
is bounded. In fact $F(u,v)\equiv F(1,0)u^D\bmod v$ with
$F(1,0)\ne0$, so $\gcd(F(u,v),v)$ divides $|F(1,0)|$ and the
common divisor divides $b|F(1,0)|^D$. Before division the largest
absolute value is comparable to $M^D$. This follows by homogeneity
and compactness, as $F(U,V)$ and $bV^D$ have no common zero on
$\max(|U|,|V|)=1$.

Outside finitely many primes, a prime not dividing $v$ that
divides the first or second term must divide a homogenized
squarefree factor of $P(P-1)$ at $(u,v)$. After extracting the
$k$ specified factors, the remaining form costs at most
$(D+1-k)\log M+O(1)$ in log radical. Consequently
\[
 (D-o(1))\log M
 \le\log\operatorname{rad}\!\left(v\prod_j|u+h_jv|\right)
       +(D+1-k)\log M+O(1),
\]
which proves the estimate.
\end{proof}

\begin{theorem}\label{md:many}
Assume rational $abc$. Fix $r\ge2$ and $k\ge r+1$ distinct integer
offsets. Only finitely many $1<a_1<\cdots<a_r$ have, at each offset
$h$, all entries $a_j+h>1$ and an integral multiplicative relation
among them with nonzero exponent at $a_r+h$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{md:many}]
Every prime of $a_r+h$ divides at least one other entry in its
row. Therefore the radical of the product of all $a_r+h$ divides
$\prod_{j<r}(a_r-a_j)$, which is at most $a_r^{r-1}$.
Lemma~\ref{md:manyrad} gives an incompatible lower bound for
unbounded $a_r$. Bounding $a_r$ leaves only finitely many tuples.
\end{proof}

In particular this covers $r+1$ arbitrary translates of a minimally
dependent $r$-tuple, meaning that every translated row is dependent
and each of its proper subtuples is independent. At $k=r$ the
two leading constants coincide. The three-row proof above treats
that boundary in dimension three for arbitrary fixed shifts.

\subsection{Relations on varying subtuples}

When the last entry is allowed to drop out, a bounded prefix of
the tuple may account for many offsets. We quantify this effect
before giving a four-dimensional application.

\begin{proposition}\label{md:prefix}
Assume rational $abc$. Fix $r\ge4$ and a set $J$ of $k$ distinct
nonnegative offsets containing zero. Suppose
$1<a_1<\cdots<a_r$ run through a sequence with each translated
row dependent. If $a_1\to\infty$, then
\[
                     k\le r(r+1)/2-4.
\]
More generally suppose the first $p$ entries are fixed,
$1\le p<r$, and $a_{p+1}\to\infty$. At most
$(r-p)(r-p+1)/2$ offsets have the first $p$ entries independent.
In particular, if $k>r(r+1)/2-4$ then $a_2$ is bounded in terms
of $J,r$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{md:prefix}]
For each offset choose a relation and assign the row to the
largest index $j$ with nonzero exponent. Pass to a subsequence
with these assignments fixed. With $p=0$ denoting the first
case, suppose $j>p$ has $l\ge2$ assigned rows. Each prime of
$a_j+h$ in those rows either divides one of the fixed entries
$a_i+h$, $i\le p$, or divides some $a_j-a_i$ with $p<i<j$.
Thus Lemma~\ref{md:manyrad} gives
\[
 (l-1-o(1))\log a_j\le (j-p-1)\log a_j+O(1).
\]
It follows that $l\le j-p$, also true for $l\le1$.
For $p\ge1$ sum over $j>p$, since every row independent on
the prefix must be assigned to such a $j$.

For $p=0$ the rows assigned to the first three indices together
number at most two. Otherwise the first three entries would
give three dependent translates with their smallest coordinate
tending to infinity. Translating by the least of these offsets,
Theorem~\ref{md:step} precludes this, as all exceptional pairs
are fixed in a finite list and the additional family has smallest
entry two. Thus $k\le2+\sum_{j=4}^r j$. Finally if $a_2$ were
unbounded we could take a subsequence with $a_2\to\infty$
and either $p=0$ or $p=1$. A single entry greater than one is
independent at every offset. The bound for $p=1$ is
$r(r-1)/2\le r(r+1)/2-4$, proving the assertion.
\end{proof}

\begin{corollary}[Counting by the first $r-1$ entries]\label{md:quad}
Under the hypotheses on $r,J$ of Proposition~\ref{md:prefix},
assume rational $abc$ and $k>r(r+1)/2-4$. Suppose also that for
each $2\le p\le r-2$ and each $1<b_1<\cdots<b_p$ the number
of offsets at which this $p$-tuple is independent exceeds
$(r-p)(r-p+1)/2$.

Let $\mathcal T_i$ denote the set of increasing $(r-1)$-tuples
of integers greater than one with exactly $i$ independent rows
over $J$. Then $\mathcal T_0,\mathcal T_1$ are finite. Up to
finitely many exceptions, all increasing $r$-tuples dependent
at every offset are obtained as follows.
\begin{enumerate}
\item For a tuple in $\mathcal T_0$ take any $a_r>a_{r-1}$.
\item For a tuple in $\mathcal T_1$, with independent offset
$h$, take any $a_r>a_{r-1}$ for which $\log(a_r+h)$ lies in
the rational span of the $r-1$ shifted logarithms at $h$.
\end{enumerate}
In particular the count up to $a_r\le H$ is
\[
 |\mathcal T_0|H+\lambda_J(\log H)^{r-1}+O_{J,r}((\log H)^{r-2}),
 \qquad \lambda_J\ge0,
\]
where $\lambda_J>0$ exactly when $\mathcal T_1$ is nonempty.
If both sets are empty the count is bounded. For $r=4$ the
hypotheses hold whenever $k\ge7$ and six of the offsets lie
in an interval of length $100$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{md:quad}]
By Proposition~\ref{md:prefix}, $a_2$ is bounded. If $a_{r-1}$
were unbounded, take a sequence with $a_{r-1}\to\infty$, then
a subsequence with the first $p$ entries fixed and
$a_{p+1}\to\infty$, for some $2\le p\le r-2$. The proposition
contradicts the assumed lower bound for independent offsets.
Hence $a_{r-1}$ is bounded among solutions. Each tuple in
$\mathcal T_0$ or $\mathcal T_1$ extends to a solution, in the
latter case by taking $a_r+h=(a_1+h)^m$ for sufficiently large
$m$. This proves finiteness of both sets. For each fixed prefix,
two independent offsets would force two translates of $a_r$ to
have prime support in a fixed finite set, giving only finitely
many values by \eqref{md:twoabc}. This proves the description.

For one independent offset use the lattice of integral valuation
vectors in the span of the $r-1$ shifted entries, as in
Section~\ref{sec:paircounts}. It has rank $r-1$, and the cone
in the nonnegative orthant contains $r-1$ independent vectors.
Intersect it with $\sum_\ell x_\ell\log\ell\le1$, summing over
the finite prime support. This gives a compact polytope of
positive volume for the measure giving the lattice covolume one.
Its dilation by $\log(H+h)$ counts the possible $a_r$ by its
lattice points, apart from $O_{J,r}(1)$ values below the lower
cutoff. In a lattice basis the unit cubes meeting the boundary
lie in a bounded neighborhood of finitely many dilated faces,
of total volume $O_{J,r}((\log H)^{r-2})$. This proves the formula
with $\lambda_J$ the sum of these normalized volumes.

For $r=4$ only the condition at $p=2$ remains to be checked
once $k\ge7$. The table in the proof of Corollary~\ref{md:four}
allows at most two offsets of pair dependence among the specified
six, leaving at least four independent offsets as required.
\end{proof}

\subsection{A variable common spacing}

Let $J$ now consist of $k\ge2$ distinct fixed integers, and let
$d$ vary over positive integers. At each $h\in J$ require that
all the entries $a_i+hd$ be greater than one and that a relation
among them have nonzero exponent at $a_r+hd$. Continue to require
$1<a_1<\cdots<a_r$. Put
\[
 H_*=\max(a_r,d),\qquad g=\gcd(a_r,d),\qquad M=H_*/g .
\]
\begin{theorem}[Variable spacing]\label{md:dilate}
Assume rational $abc$. As $M\to\infty$ the above solutions satisfy
\begin{equation}\label{md:spacingcost}
 (k-1-o(1))\log M
 \le\log\operatorname{rad}(d/g)
   +\log\operatorname{rad}\!\left(\prod_{i<r}(a_r-a_i)\right).
\end{equation}
For every fixed $0<\delta<1$ the following sets of tuples,
including the spacing $d$, are finite.
\begin{enumerate}
\item $k\ge r+2$ and $g\le H_*^{1/r-\delta}$.
\item $k\ge r+1$, $g=1$ and
$\operatorname{rad}(d)\le H_*^{1-\delta}$.
\end{enumerate}
In the first assertion one may in particular take $g$ bounded,
by choosing $\delta<1/r$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{md:dilate}]
Use Lemma~\ref{md:manyrad} with $u=a_r/g$ and $v=d/g$.
Each prime of $u+hv$ divides $a_r+hd$, hence also another entry
in the same row. It divides one of the fixed differences
$a_r-a_i$ for that tuple. This proves \eqref{md:spacingcost}.
In the first case $\log\operatorname{rad}(d/g)\le\log M$,
so an unbounded sequence would give
\[
 (r-o(1))(1-1/r+\delta)\log H_*
 \le (k-2-o(1))\log M\le(r-1)\log H_*,
\]
which is impossible. In the second case $M=H_*$ and the right
side of \eqref{md:spacingcost} is at most $(r-\delta)\log H_*$.
\end{proof}

At the boundary $k=r+1$, $g=1$, an unbounded sequence would
require both $\log\operatorname{rad}(d)$ and every
$\log\operatorname{rad}(a_r-a_i)$ to be $(1+o(1))\log H_*$.
Also any two distinct indexed differences $a_r-a_i$,
$a_r-a_j$ would have gcd of logarithm $o(\log H_*)$. Indeed
the radical of the product of all differences divides their least common
multiple, so each such gcd costs at least its logarithm in the
upper bound by the product. The result places no restriction
of bounded size on the step in advance.

\section{Unconditional counting by the geometry of two rows}\label{sec:count}

In this section and Section~\ref{sec:trace} we make no $abc$ assumption.
Write $L=\log(2H)$.
\begin{lemma}[High degrees]\label{lem:high}
For each fixed $D_0\ge2$ the union of components of degree at
least $D_0$ arising from the two rows contributes
$O_s(H^{1/D_0}L^{32})$ points counted by $N_{\{0,s\}}(H)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:high}]
For $h=0,s$ use a primitive relation vector
$\mathbf m_h$ as in~\eqref{md:rel}. The minor argument there
bounds every component by $O_s(L^2)$ using only prime factorization.
All components are nonzero. Clearing negative powers, each
relation gives a surface of degree $O_s(L^2)$ in the coordinates
$X_1,X_2,X_3$. The surface is geometrically integral. Indeed
a primitive character on a split torus extends to a lattice
basis, and clearing powers adds no coordinate plane. The two
surfaces are distinct. To see this, use the parametrization of
the first torus by two independent parameters. The restrictions
of any two of $X_1,X_2,X_3$ are independent characters, since
the omitted exponent is nonzero. Consequently on the curve
$X_1=-s$ inside this torus the other two coordinates are
nonconstant on each component. At a generic point there,
the second relation after clearing powers would have just one
side zero.

By B\'ezout there are $O_s(L^4)$ curve components for each of
$O_s(L^{12})$ pairs of vectors and their degrees are $O_s(L^4)$.
We work on the open set where the two rows have nonzero entries.
A component not defined over $\mathbb Q$ has all its rational
points in the intersection with a distinct conjugate, hence
$O_s(L^8)$ of them. For an absolutely irreducible curve of degree
$D$ defined over $\mathbb Q$, the affine curve bound of Castryck,
Cluckers, Dittmann and Nguyen~\cite[Theorem~3]{CCDN} gives
\[
                O\bigl(D^3 H^{1/D}(\log H+D)\bigr)
\]
integral points in the box. Thus for any fixed $D_0\ge2$, all
components of degree at least $D_0$ together cost
$O_s(H^{1/D_0}L^{32})$.
\end{proof}

\subsection{A uniform reduction to fixed curves}
\begin{lemma}[Bounded degree forces bounded relations]\label{lem:fixed}
On a component of degree $D$ meeting the counted set, the
coordinate divisors of either row have rank two and its primitive
exponents are bounded by $2D^2$. Only finitely many such components
of bounded degree occur. On any one of them a third row at offset
$t$ contributes $O_{D_0,s,t}(L^8)$ points unless a third relation
holds identically, where $D<D_0$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:fixed}]
On the smooth projective model of a component meeting the counted
set, write $X_i$ for its coordinate functions. Each $X_i+h$
has divisor of poles of degree at most $D$, since the hyperplane
at infinity gives a common pole bound. For either $h=0,s$,
we claim that the three divisors $\operatorname{div}(X_i+h)$
have rank two. The rank is at most two by the relation and is
positive since at least one coordinate varies.

Suppose it is one. The subgroup generated by the three divisors
is then cyclic with a generator that is itself principal, obtained
by an integer combination. Hence $X_i+h=c_i U^{n_i}$ for a
nonconstant function $U$, constants $c_i$ and integers $n_i$.
At a point over a counted triple normalize $U$ to be one,
so $c_i$ are distinct positive real numbers. Write $k=s$ if
$h=0$ and $k=-s$ otherwise. The other relation is an identity in
the variable $U$ among the three functions $c_iU^{n_i}+k$.
If both signs of $n_i$ occur, poles at zero and at infinity must
each be shared by at least two factors, impossible with three.
Replacing $U$ by $1/U$ if necessary, all $n_i$ are nonnegative.
Exactly one positive exponent is impossible by examining a zero.
For the positive exponents, every zero must be shared by at least
two factors, so their radii $(|k|/c_i)^{1/n_i}$ are all equal.
After rescaling $U$ by that common radius, the nonconstant factors
are proportional to $U^{n_i}+\operatorname{sgn}(k)$. The largest
$n_i=N$ occurs just once since the $c_i$ are distinct.
A primitive root of order $2N$ when $k>0$, or of order $N$ when
$k<0$, occurs only in this factor. This contradiction proves the claim.

Two independent valuation rows now bound the primitive relation
coefficients by $2D^2$, by their cross product. Thus for fixed
$D_0$ there are only finitely many surface pairs and components of
degree below $D_0$. On each such curve, if a further full row at
$t$ is required, its relation either holds identically or cuts
out $O_{D_0,s,t}(L^2)$ points per possible vector by B\'ezout.
There are $O_t(L^6)$ such vectors. It therefore suffices in the
three-row case to treat a fixed curve on which at least one
such third identity holds.
\end{proof}

\subsection{Points at infinity}
\begin{lemma}[Siegel reduction]\label{lem:siegel}
A fixed component with infinitely many counted points has
rational smooth model. In the two-pole case its contribution is
at most a fixed power of $L$, and the poles form a conjugate pair.
In the one-pole case it has a polynomial parametrization over
$\mathbb Q$ of maximum degree $D$, with all three coordinates
nonconstant.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:siegel}]
By Siegel's theorem in the form recalled in
\cite[\S1.2]{Zan}, an affine curve with infinitely many integral
points has genus zero and at most two points at infinity on its
smooth model. In the two-point case its count is at most a fixed
power of $\log(2H)$. Indeed, over a fixed number field identify
the smooth projective model with the projective line, and send
the two points to zero and infinity. The parameter and its inverse
are regular on the normalization of the affine curve, so integral
over its coordinate ring. Clearing denominators in their monic
equations shows that at integral points the parameter is a unit
outside a fixed finite set of places. Its logarithmic height is
$O(L)$ since it is a fixed rational function of the coordinates
away from finitely many points. The logarithmic lattice of the
unit group outside that set gives the assertion by counting in
a box, with finite kernel. The finitely many singularities
are harmless. Such fixed powers are absorbed by $H^\epsilon$
or by a fixed positive power of $H$.
If the two points are rational, the contribution is finite. The
smooth model has a rational point and the parameter can be chosen
over $\mathbb Q$. Both it and its inverse then have bounded
denominators at integral points, by the same monic equations.
Indeed for a regular function integral over the coordinate ring
we can multiply by a fixed integer that clears all coefficient
denominators, making its specializations algebraic integers.
A reduced rational number whose numerator and denominator are
both bounded takes only finitely many values.

With one point at infinity and infinitely many counted points
we can take a rational parameter over $\mathbb Q$, since there
is a smooth rational point and the unique point at infinity is
rational. The coordinates are polynomials $A,B,C$ of degrees
$a',b',c'$ with $a'\le b'\le c'=D$, ordered by the values
$A<B<C$ along an infinite sequence tending to positive infinity
in the parameter, after reversing its sign if necessary. Their
leading coefficients are positive. The equality $c'=D$ follows
by taking a generic affine linear combination, whose pole divisor
is the pullback of a hyperplane of degree $D$.
None is constant, as otherwise the divisors of the other two
are dependent, contradicting the rank assertion.
\end{proof}

\begin{proof}[Proof of the three-row bound in Theorem~\ref{md:count}]
By Lemmas~\ref{lem:high}--\ref{lem:siegel} only a fixed one-pole
component with three identities remains to be excluded. Denote its
coordinates by $A,B,C$ in order of increasing values on the
chosen end of the parameter line.
For every row holding identically, each root of a shifted
coordinate must be a root of another coordinate in that row.
For $j$ distinct shifts the union of roots of the $j$ translates
of $C$ has cardinality at least $(j-1)D+1$. Indeed all excess
multiplicities are counted by $C'$ of degree $D-1$.
These roots are all zeros of $(C-A)(C-B)$, a nonzero polynomial
of degree at most $2D$. This excludes $j=3$ in every degree,
which proves the estimate upon taking $D_0>1/\epsilon$.
\end{proof}

For two rows consider henceforth a one-pole parametrization as
in Lemma~\ref{lem:siegel}. We use the notation $A,B,C$ and
$a',b',c'=D$ of its proof. The shift $s$ is a positive integer.
\subsection{Independence and equal degrees}
\begin{lemma}[Distinct degrees]\label{lem:distinct}
The two exponent vectors are independent, and after a positive
real rescaling we have monic polynomials with $a'<b'<c'$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:distinct}]
The two vectors are independent over
$\mathbb Q$. Otherwise the same dependence holds twice. Write
it as one coordinate equal to the product of the other two
to positive rational powers, using the singleton sign of the
relation. At both shifts every zero of each of those two
coordinates would also be a zero of the singleton coordinate.
By the derivative count just given and the degree of their
difference, the singleton must have strictly larger degree than
each of the other two. It is therefore $C$, with
$C=A^u B^v$ and $u+v>1$ by degrees. But then
$(1+s/A)^u(1+s/B)^v>1+s/C$ along the sequence, impossible.

The degree vector spans the common kernel, by taking pole orders
at infinity. Taking logarithms of the leading coefficients in
both identities shows that this logarithm vector is also in the
kernel. Rescale the real parameter so that all polynomials are
monic. More precisely, for the actual positive values at large
parameter $T$, the vector $(\log A,\log B,\log C)$ pairs to zero
with the first relation and to $O(T^{-a'})$ with the second,
by removing the shifts inside the logarithms. Thus any two
coordinates of equal degree $b$ have difference $O(T^{b-a'})$.

If $b'=c'=D$, then $\deg(C-B)\le D-a'$. Among the roots of
$C(C+s)$ at least $a'+1$ must therefore be shared with the
corresponding translate of $A$ but not of $B$. The analogous
statement for $B$ requires another $a'+1$ such roots of
$A(A+s)$, disjoint from the first set. This is impossible.

Suppose $a'=b'<D$. Then $B=A+\delta$ with $\delta>0$.
The first two coordinates are coprime in each row as polynomials.
The singleton must therefore be $C$ in both rows. Thus
\[
 C=A^u B^v,\qquad C+s=(A+s)^w(B+s)^z,
 \qquad u,v,w,z>0,\quad u+v=w+z=D/a'.
\]
In fact all four exponents are integral. If one is not integral,
say with reduced denominator $m>1$, then every root of its base
has multiplicity divisible by $m$ by taking orders. This consumes
at least $a'/2$ zeros of $A'$ with multiplicity. Two such bases
in different fibres of $A$ are impossible since $\deg A'=a'-1$.
Identical bases across the two rows would give a common root
of $C$ and $C+s$. Thus at most one exponent is nonintegral.
The equality of the two sums of exponents rules out even one.

We may now view $C$ as $P(A)$ for
$P(X)=X^u(X+\delta)^v$ of degree $n=u+v$. The four roots of
$P(X)(P(X)+s)$, two in each fibre, are distinct. They number
at least $n+1$, so $n\le3$. Comparing coefficients at degree
$n-1$ gives $(v-z)\delta=ns$. For $n=2$ this is impossible.
For $n=3$ it gives $v=2,z=1$, $\delta=3s$, whereas evaluation
at $X=0$ gives $s=4s^3$. This excludes equal small degrees
without any upper bound on $D$.
\end{proof}

\subsection{Strictly increasing degrees and a divisibility obstruction}
In the remainder $a'<b'<c'$. Write the identities at the positive
end of the real parameter line as
\[
 C=A^u B^v,\qquad C+s=(A+s)^w(B+s)^z,
 \qquad a'u+b'v=a'w+b'z=c'.
\]
The exponents are nonzero rationals, now of either sign, and
$v\ne z$ by independence. All identities with rational powers
are used either in a positive real interval, near infinity after
fixing the leading term, or as polynomial identities after
clearing denominators.

\begin{lemma}[Divisibility of the degrees]\label{lem:divide}
If $a'\mid b'$, then $a'=1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:divide}]
Put $n=b'/a'$ and $r=w/(v-z)$. Dividing
the two identities gives
\[
 B=A^n(1+s/A)^r (1+s/B)^{z/(v-z)}(1+s/C)^{-1/(v-z)}.
\]
Since $B/A^n\to1$ and $B/C\to0$, expansion of the last two
factors gives
\[
 B=\sum_{i=0}^{n}\binom{r}{i}s^i A^{n-i}
       +\frac{sz}{v-z}+o(1).
\]
Both sides apart from the error are polynomials in $T$, hence
they agree identically. Now positive integral powers of $C$
and $C+s$ belong to $\mathbb C(A)$. Every conjugate of $C$
over this field is both $\zeta C$ and $\xi(C+s)-s$ for roots of
unity $\zeta,\xi$. Nonconstancy forces $\zeta=\xi=1$, so
$C\in\mathbb C(A)$. The normalization parameter generates the
same function field as $A,B,C$. Consequently
$[\mathbb C(T):\mathbb C(A)]=1$, as claimed.
\end{proof}

\subsection{Two constraints from the expansion at infinity}\label{moments5}
Write $(a,b,c)$ for $(a',b',c')$ and allow either row to be the first.
Use $(A,B,C)$ for this row, $k=\pm s$ for the shift to the other,
and $(u,v),(w,z)$ for the exponent pairs in this order. Translate
the parameter so the coefficient of $T^{a-1}$ in $A$ vanishes.
In particular $A=T$ when $a=1$.

\begin{lemma}[Root moments and the first omitted term]\label{lem:moments}
In each row the union of distinct zeros has size at least $a+1$.
One has $v,z>0$ and the expansion \eqref{firstomitted} below.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:moments}]
\textbf{Root counts within one row.}
For $F=A,B,C$ of degree $d$, the three series
$d^{-1}\log(F/T^d)$ agree in all orders $T^{-j}$ with $1\le j<a$.
Indeed, the vector of unnormalized coefficients is in the common
kernel of the two relations, since a translation of the values
affects only orders at least $a$. In particular for $a\ge2$ all
three polynomials have vanishing subleading coefficient. Expanding
$\log(1-\alpha/T)$ for every root $\alpha$, we see that the
normalized multiplicities $\operatorname{ord}_\alpha(F)/d$
have the same moments of orders $1,\ldots,a-1$. Their zeroth
moments are all one. If the union of the roots had at most $a$
elements, the Vandermonde matrix on those elements would force
equality of all three multiplicity vectors. The divisor rank
would be one. Hence each row has at least $a+1$ distinct roots
in its union. In particular $v>0$. Indeed, if $v<0$, then $u>0$
and the zeros of both $B$ and $C$ would lie among those of $A$.
Likewise $z>0$. When $u>0$ the union is the root set of $C$,
and when $u<0$ it is that of $B$. These statements use valuations
of identities with denominators cleared.

\par\smallskip\noindent\textbf{The first omitted term.}
Put
\[
 r=\frac{w}{v-z}=\frac ba+\frac{u}{v-z},\qquad
 \delta=\frac{kz}{v-z},\qquad
 P=A^{b/a}(1+k/A)^r .
\]
Thus $r\ne0,b/a$ and $\delta(\delta+k)\ne0$. The same division
of identities as before yields
\begin{equation}\label{firstomitted}
 B=P+\delta-\frac{k}{v-z}T^{b-c}
            +O(T^{b-c-1}+T^{-b}).
\end{equation}
In fact $B/P=(1+k/B)^{z/(v-z)}(1+k/C)^{-1/(v-z)}$,
so $P/B=1+O(T^{-b})$ and $P/C=T^{b-c}(1+O(T^{-1}))$.
Thus $B$ is the polynomial part of $P$ plus $\delta$.
If $c-b<b$, the coefficient of $T^{b-c}$ in $P$ must be
$k/(v-z)$, in particular nonzero.
\end{proof}

\subsection{The two smallest possible first degrees}
\begin{lemma}[Linear and quadratic first coordinate]\label{lem:small}
The case $a=1$ is impossible in every degree. For $a=2$ neither
$c=b+1$ nor an even gap $0<c-b<b$ is possible, and $(2,3,6)$
is excluded as well.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:small}]
\textbf{A linear first coordinate in every degree.}
If $a=1$ and $c\ge b+2$, the coefficient of $T^{-1}$ in
$P=T^b(1+k/T)^r$ gives $\binom r{b+1}=0$. Thus
$r\in\{1,\ldots,b-1\}$ and
$B=T^{b-r}(T+k)^r+\delta$. Now $B(0)$ and $(B+k)(-k)$ are
nonzero, so $u,w>0$ by orders. But then $r>b$ for $v>z$ and
$r<0$ for $v<z$.

Let $a=1$ and $c=b+1$. First $v=1$ in either row is impossible.
Otherwise $C=TB$. In the second row all roots of $B+k,C+k$
outside $-k$ occur in both polynomials, and hence equal $1$.
At least one such root exists by the union bound. Let $j,l$
be the orders at $-k$ of $B+k,C+k$. Their root sums coincide
since $C=TB$ and $b\ge2$. Thus $(l-j)(k+1)=1$. The nonzero
integer $k$ must be $-2$, and $l=j-1$. Evaluating $C+k$ at
zero in absolute value gives $2=2^l$. Hence $l=1$, $j=2$.
Both shifted polynomials vanish at $2$, impossible since
$C(2)=2B(2)$.

The two fibres of $C$ have at least $b+2$ distinct roots in
total. If $b=2h+1$, choose the row with at least $h+2$ roots.
At least $h+1$ are nonzero and are roots of $B$, one simple in
$B$. Thus $v$ is a positive integer, and $v\ge2$ would use
all of degree $2h+2$ on those $h+1$ roots, impossible. For
$b=2h$ the same argument excludes a row with $h+2$ or more
roots. Each row therefore has $h+1$ roots of its last coordinate.
If $v$ is integral, it must equal $2$, since the $h$ nonzero
roots already cost at least $hv$ in $C$, with another root
required if there are just $h$ nonzero roots. If $v$ is
nonintegral, the $h$ nonzero roots must all be double in $B$,
so $v=1/2$ by the same degree budget. As $v\ne z$, take
$v=2$, $z=1/2$. Then $r=(b+2)/3$, and \eqref{firstomitted}
requires
\[
                  \binom{(b+2)/3}{b+1} k^b=2/3.
\]
An integer upper entry gives zero. Otherwise every factor in
the falling product has $3$-adic valuation $-1$, so
$b\,\operatorname{ord}_3(k)=b+\operatorname{ord}_3((b+1)!)$.
The factorial valuation lies strictly between zero and $b$,
by summing $\lfloor(b+1)/3^j\rfloor$ for $j\ge1$. This is a
contradiction.

\par\smallskip\noindent\textbf{A quadratic first coordinate.}
Here $b$ is odd by the divisibility obstruction. Set $A=T^2+d$.
Only odd powers occur in $P$. Hence $B=Q+f$ for a monic odd
polynomial $Q$ and $f=\delta$. This already excludes an even
gap $c-b<b$ by \eqref{firstomitted}, including $(2,3,5)$.

For $c=b+1$ we give an argument valid for every odd $b\ge3$.
Write $x=T^{-2}$ and $Q=T^b R(x)$, where $R(0)=1$ and
$\deg R\le(b-1)/2$. In $C=A^uQ^v(1+f/Q)^v$, the odd part
comes from odd powers of $f/Q$ and its only polynomial term is
$vfT$. Dividing this part by $vfT$ gives an identity of series
\[
 1=(1+dx)^u R^{v-1}
     \left(1+\frac{(v-1)(v-2)f^2}{6}x^b+O(x^{b+1})\right).
\]
The first two factors have product $1+O(x^b)$. Its logarithmic
derivative has numerator $udR+(v-1)(1+dx)R'$ over $(1+dx)R$.
This numerator vanishes to order at least $b-1$ and has degree
at most $(b-1)/2$, hence is zero. Thus the product is identically
one. Comparing order $b$ forces $v=1$ or $2$. In the latter case
$u=-(b-1)/2$ and $Q=TA^{(b-1)/2}$. This is impossible since
$A^{(b-1)/2}C=B^2$ and $B=Q+f$ is coprime to $A$. Both rows
therefore have exponent one on the middle coordinate, a
contradiction.

For $(2,3,6)$ take a row in which $A$ has two distinct roots.
They cannot both be zeros of $Q+f$, since they are opposite and
$f\ne0$. Hence $u$ is a positive integer. The degree identity
gives $v=2/3$ or $4/3$. Clearing the integral power of $A$ shows
that $B$ must be a cube. Its subleading coefficient vanishes, so
$B=T^3$, contrary to its nonzero constant.
\end{proof}

\subsection{The remaining quintic and sextic possibilities}
\begin{lemma}[Degrees five and six]\label{lem:six}
No one-pole component with $a\ge3$ can have $c\le6$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:six}]
If $a\ge3$ and $c\le6$, the only remaining triples are
$(3,4,5)$, $(3,4,6)$, $(3,5,6)$ and $(4,5,6)$. We use
the following convention in each row. An exterior root of $B$
is one that is not a root of $A$. An exclusive root of $A$ is
one that is not a root of $B$. At a simple exterior root $v$
is a positive integer. At a simple exclusive root $u$ is a
positive integer. If either exponent is integral, the denominator
of the other divides every multiplicity of its own base. This
follows by taking orders even at shared roots.

\par\smallskip\noindent\textbf{The patterns $(3,4,c)$.}
Write $A=T^3+dT+e$. The polynomial part in \eqref{firstomitted}
gives
\[
 B=T^4+\tfrac43dT^2+(\tfrac43 e+rk)T+\tfrac29d^2+\delta .
\]
Thus $A\nmid B$, since otherwise $B=TA$ by centering, which
first gives $d=0$ and then $\delta=0$. If $d=0$ and $c=5$,
the powers $4-3j$ in $P$ cannot include $-1$. For $d=0$ and
$c=6$ choose a row with $A$ separable. There is a simple
exclusive root, so $u=1$ and $v=3/4$. Then $B$ is a fourth
power, necessarily $T^4$, a contradiction. We may therefore
assume $d\ne0$. In either row $A$ is separable or has one
double and one simple root.

Suppose $u>0$. There is at least one exterior root since the
union has size at least four. A simple one would give $v=1$
by $4v<c$. This forces $u=1/3$ or $2/3$, so $A$ is a cube,
impossible. If every exterior root is repeated, there must be
a simple exclusive root. For separable $A$ this follows from
$A\nmid B$. Otherwise at least two exterior roots are needed
and they use up the entire degree of $B$. We get $u=1$, so
$v=1/2$ or $3/4$. The latter gives $B=T^4$ contrary to $d\ne0$.
The former gives $c=5$ and $B$ is a square.

Suppose instead $u<0$. Then $B$ has four distinct roots and
covers all roots of $A$. Thus $A$ cannot be separable and
$A=(T-\alpha)^2(T+2\alpha)$ for some $\alpha\ne0$. An exterior
root gives integral $v$ and the simple root of $A$ then gives
integral $u$. At $\alpha$,
\[
                  2u+v=(2c-5v)/3\ge0.
\]
Hence $v=2$, and $u=(c-8)/3$ is integral only for $c=5$.
Because $v\ne z$, one row must now have a square middle
coordinate and the other must have negative first exponent.
A centered monic quartic square is even, so both middle
coordinates are even. In the negative case the four roots of
$B$ must therefore be $\pm\alpha,\pm2\alpha$. Its quadratic
coefficient is $-5\alpha^2$, whereas $4d/3=-4\alpha^2$.

\par\smallskip\noindent\textbf{The pattern $(3,5,6)$.}
With the same cubic $A$ the polynomial part gives
\[
 B=T^5+\tfrac53 dT^3+(\tfrac53e+rk)T^2+\tfrac59d^2 T
      +\text{constant}.
\]
When $d=0$ the constant is $\delta$. Thus $B$ is never a fifth
power. Also $A\nmid B$, since otherwise $B=A(T^2+2d/3)$ by its
two highest coefficients after the leading one. The linear
coefficient would give $2d^2/3=5d^2/9$ and then the constant
would be zero. A separable $A$ gives a simple exclusive root,
$u=1$ and $v=3/5$, forcing $B$ to be a fifth power. This also
excludes $d=0$, since one of the two cubics would be separable.

We are left with a simple and a double root of $A$. If $u>0$,
the simple root must be shared, by the same fifth-power
argument. We need at least two exterior roots. A simple one
would give $v=1$, $u=1/3$, impossible for this cubic. Thus
they are both double and the shared root is simple in $B$,
using up its degree. At an exterior root $2v$ is integral,
and $0<v<6/5$ with $v\ne1$, so $v=1/2$ and $u=7/6$.
The double root of $A$ is exclusive and $2u$ is not integral.
If $u<0$, both roots of $A$ occur in $B$ and its double root
has multiplicity exactly one in $B$, since $A\nmid B$. At least
two exterior roots must fit into the remaining degree at most
three. A simple one makes $v$ integral, hence $v\ge2$. At the
double root of $A$ the order of $C$ would be
$2u+v=4-7v/3<0$.

\par\smallskip\noindent\textbf{The pattern $(4,5,6)$.}
If either $A$ or $B$ is a power of a single linear polynomial,
centering and the normalized coefficients at orders two and
three force $A=T^4+d$. The same holds if $A\mid B$, since
$B=TA$ would give equal unnormalized coefficients at those
orders as well. But then the powers $5-4j$ in $P$ cannot
include $-1$, contradicting \eqref{firstomitted}.

Suppose $u>0$. A simple exterior root would give $v=1$ and
$u=1/4$, forcing a fourth power. A simple exclusive root would
give $u=1$ and $v=2/5$, forcing a fifth power. If $A$ has
$t$ distinct roots, at least $2t-4$ are simple and must occur
in $B$. We also need at least $5-t$ exterior roots, each of
multiplicity at least two. Thus $\deg B\ge 2t-4+2(5-t)=6$,
impossible. If $u<0$, then $B$ has five distinct roots and
covers the roots of $A$. Hence $A$ has a multiple root and
an exterior root gives integral $v\ge2$. A root of $A$ of multiplicity $j\ge2$
requires $(6-3v)/2=2u+v\ge ju+v\ge0$ since $u<0$. This forces $v=2$ in each row,
again impossible. This completes the exclusion through degree six.
\end{proof}

\subsection{The septic case}\label{degreeSeven}
\begin{proposition}[The final degree obstruction]\label{lem:seven}
A one-pole component as in Lemma~\ref{lem:siegel} cannot have
degree seven. Consequently $D\ge8$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{lem:seven}]
We now exclude $c=7$. First, some row has positive first
exponent. Otherwise every root of $C$ would be a root of $B$
and every root of $C+k$ a root of $B+k$. By the derivative
count, $C-B$ would then have at least eight distinct roots.
In all cases $v,z>0$ by the root count in Section~\ref{moments5}.

\par\smallskip\noindent\textbf{Two small starting degrees.}
The linear case has been settled in all degrees. For $a=2$,
only $b=3,5$ need consideration and $b=5$ is excluded by the
even gap. For $b=3$, any row with separable $A$ has a simple
exclusive root, while if $A=T^2$ then $B(0)=\delta\ne0$.
Thus $2u$ is a positive integer. The order of $A^u$ at every
finite point is integral, and $3v=7-2u$ is integral. A denominator
three in $v$ would force $B=T^3$, impossible. Hence
$v\in\{1,2\}$. Order the rows with $v=1,z=2$, so
$u=2,w=1/2$. The second quadratic cannot have simple roots.
Consequently $A+k=T^2$, $C=A^2B$ and $C+k=T(B+k)^2$.
Now $B(0)=\delta=-2k$. At zero the last identities give
$k-2k^3=0$, impossible for a nonzero integer $k$.

\par\smallskip\noindent\textbf{Common restrictions for $a\ge3$.}
The divisibility obstruction leaves
\[
 (a,b)\in\{(3,4),(4,5),(5,6),(4,6),(3,5)\}.
\]
In all five cases $7-b<b$. If $A=T^a+d$, all powers in $P$
would have the form $b-aj$, excluding $b-7$ contrary to
\eqref{firstomitted}. Thus neither $A$ nor $B$ has only one
distinct root. Indeed a centered one-root $B$ would be $T^b$
and the common log coefficients through order $a-1$ would force
$A=T^a+d$. The same argument excludes $B=T^{b-a}A$ because
the unnormalized coefficients would already agree. For $b=a+1$
this rules out $A\mid B$. For $(3,5)$ the earlier coefficient
comparison proving $A\nmid B$ is independent of $c$.

If neither exponent is integral in a row, every root of the
union must consume at least two units of degree in $AB$,
since a simple root of only one coordinate would give an
integer exponent. Thus $a+b\ge2(a+1)$, and for $b=a+2$
every root consumes exactly two. If $b=a+1$ and $u<0$, then
$B$ has $a+1$ simple roots and covers the roots of $A$, with
an exterior root. Hence $v$ is integral and $A$ has a multiple
root since $A\nmid B$. At a root of multiplicity $j\ge2$,
\[
                2u+v\ \ge\ ju+v\ \ge\ 0 .
\]

\par\smallskip\noindent\textbf{The patterns $(3,4,7)$ and $(4,5,7)$.}
For $(3,4)$ in a positive row, integrality of at least one
exponent leaves $(u,v)=(1,1)$ or $(2,1/4)$. The latter forces
a fourth power. In a negative row
$2u+v=(14-5v)/3\ge0$ gives $v=2$, $u=-1/3$, forcing a cube.
For $(4,5)$ in a positive row the options are $(1/2,1)$ and
$(1,3/5)$, the latter forcing a fifth power. A negative row
requires $(7-3v)/2\ge0$, giving $v=2$, $u=-3/4$, forcing
a fourth power. In either pattern both middle exponents would
be one, impossible.

\par\smallskip\noindent\textbf{The pattern $(4,6,7)$.}
Here an integral $v$ would make $u=(7-6v)/4$ have denominator
four, forcing $A=T^4$. In a positive row an integral $u$
therefore gives $(u,v)=(1,1/2)$. If both are nonintegral,
an exterior root is double by the degree budget. Hence $2v$
is integral and $0<v<7/6$, so $v=1/2$, $u=1$ after all.
A negative row must cover $A$ by $B$, which has at least five
distinct roots. Every exterior root is multiple since $v$ is
nonintegral. A sextic with these restrictions has exactly
four simple shared roots and one double exterior root $\alpha$.
Then $B=A(T-\alpha)^2$, and centering forces $\alpha=0$,
already excluded. Thus the two rows cannot differ.

\par\smallskip\noindent\textbf{The pattern $(3,5,7)$.}
In a positive row an integral $u$ would give $v=4/5$ or $1/5$,
forcing a fifth power. An integral $v$ would give $u=2/3$,
forcing a cube. Hence every root uses exactly two degrees in $AB$.
A shared root must be simple in both polynomials. There is an
odd number of shared roots by parity of $\deg A$, and three
would imply $A\mid B$. Thus there is one shared root, one
double exclusive root and two double exterior roots. The last
two give $2v$ integral, so $v=1/2$, $u=3/2$.
Write $A=(T+2\beta)(T-\beta)^2$, $\beta\ne0$. Then
\[
                B=(T+2\beta)(T^2-\beta T-\beta^2)^2 .
\]
Indeed the quadratic is monic and has linear coefficient
$-\beta$ by centering. The coefficient of $T^3$ in $B$ is
$-5\beta^2$ by the normalized second moment, giving its constant
term $-\beta^2$. The other row must be negative, so $B+k$
covers the roots of $A+k$. Since $A+k\nmid B+k$, the cubic
$A+k$ also has a double root. Comparing linear coefficients
and using $k\ne0$ gives its two roots $-\beta,2\beta$.
But $B(-\beta)=\beta^5$ and $B(2\beta)=4\beta^5$
cannot both equal $-k$.

\par\smallskip\noindent\textbf{The pattern $(5,6,7)$.}
In a positive row $v=1$ would give $u=1/5$, so the only
option is $u=1$, $v=1/3$. Its middle polynomial is a cube of
a centered monic quadratic. Both middle polynomials are thus
even. The other row is negative, and we now use it as the first.
There $v$ is integral and $(14-7v)/5\ge0$, giving $v=2$,
$u=-1$. In particular $A$ divides $B^2$ and $B$ has six
simple roots. The common log coefficients at orders one and
three show that $A$ is odd apart from its constant. This
constant cannot be zero since the even squarefree $B$ covers
its roots. Hence no two roots of $A$ are opposite.
As the six roots of $B$ come in opposite pairs, $A$ has at
most three distinct roots. Each has multiplicity at most two,
so there are two double roots $\alpha,\beta$ and one simple
root $\gamma$. The roots of $B$ are exactly
$\pm\alpha,\pm\beta,\pm\gamma$. Write $S=\alpha+\beta\ne0$.
The first and third moments of $A$ vanish, so
\[
  \gamma=-2S,\qquad 2(S^3-3\alpha\beta S)+\gamma^3=0,
               \qquad \alpha\beta=-S^2 .
\]
The normalized second moments of $A$ and $B$ are then
$2S^2$ and $7S^2/3$, a contradiction. This proves $D\ge8$.
\end{proof}

\subsection{Counting all contributions of power order}\label{powers4}
\begin{proof}[Proof of Theorem~\ref{md:expansion} and the two-row bound in Theorem~\ref{md:count}]
Fix $M\ge8$ and take $D_0=M+2$. All degrees at least $D_0$
together cost
\[
 O_{s,M}\bigl(H^{1/(M+2)} L^{32}\bigr)
                  =O_{s,M}\bigl(H^{1/(M+1)}\bigr).
\]
Only finitely many curves remain. Count each just once, even
if it occurs in several surface intersections. Two distinct
curves on this list have only finitely many common points.
Curves with finitely many counted points cost $O_{s,M}(1)$,
and the two-pole case costs at most a fixed power of $L$.
It remains to treat each one-pole curve with infinitely many
counted points, necessarily of degree $D\ge8$.

Return to a rational parameter $T$ before any real scaling.
Write $P_1,P_2,P_3\in\mathbb Q[T]$ for the coordinates and
$d_i=\deg P_i$, so $d_3=D$. Away from finitely many points
the normalization is one-to-one with rational inverse. For an
integral third coordinate $c$ the parameter is a rational root
of $P_3(T)-c$. Clearing fixed denominators and applying the
rational root theorem gives a fixed positive integer $Q$ such
that $T=n/Q$ with $n\in\mathbb Z$. There is a fixed $m\ge1$
and a set $\mathcal R\subseteq\mathbb Z/m\mathbb Z$ such that
\[
               P_i(n/Q)\in\mathbb Z\ \ (1\le i\le3)
          \quad\Longleftrightarrow\quad
               n\bmod m\in\mathcal R .
\]
Indeed clear all coefficients of the three polynomials in $n$
using the same $m$, then test the integer numerators modulo $m$.

On each end $n\to+\infty$ or $n\to-\infty$ the strict order
$1<P_1<P_2<P_3$ is eventually true or eventually false.
On an end with that order, integral values have full rows with
only finitely many exceptions. To see this fix $h\in\{0,s\}$
and different indices $i,j$. The rational function
\[
            F(T)=\frac{(P_i(T)+h)^{d_j}}{(P_j(T)+h)^{d_i}}
\]
has limit one at infinity by the common scaling of the leading
coefficients. This limit is unchanged by affine reparametrization.
It is not identically one. Such an identity would give a second
relation on divisors, independent of the one with all entries
nonzero, contrary to rank two. If the two integer values are
dependent and greater than one, unique factorization writes them
as positive integral powers of a common integer $g\ge2$. Then
$F(T)$ is an integral power of $g$, so for $1/2<F(T)<2$ it must
equal one. This happens at only finitely many parameters.
There are only six pair tests, and the two three-term identities
already hold on the curve.

Put $\lambda=|\operatorname{lc}(P_3)|/Q^D$. On each end with
the required order, $P_3(n/Q)=\lambda |n|^D+O(|n|^{D-1})$
is eventually increasing with $|n|$. Thus that end supplies
\[
             \frac{|\mathcal R|}{m}\lambda^{-1/D} H^{1/D}
                      +O(1)
\]
points, with positive algebraic leading coefficient. Moreover
each allowed residue class gives three polynomials in
$\mathbb Z[N]$ whose values are counted for every sufficiently
large positive integer $N$. Substituting $n=n_0\pm mN$ makes
the nonconstant coefficients integral by the choice of $m$,
and the constant terms are integral by the residue test.

Sum over the finite list. Terms of degree $M+1$ enter the
error. The coefficients in degrees $8,\ldots,M$ are independent
of the cutoff by uniqueness of an expansion in strictly
decreasing powers. This proves the expansion and the two-row
estimate in Theorem~\ref{md:count}. The error constants need
not be effective because of Siegel's theorem.

If every coefficient vanishes, taking $M$ arbitrarily large
gives the subpolynomial estimate. Otherwise take the least
$d$ with positive coefficient and use $M=d$. The preceding
construction gives a polynomial family. Conversely, three
polynomials giving counted triples for every sufficiently
large positive integer, with last coordinate of degree $e>0$,
give $\gg H^{1/e}$ distinct triples by eventual monotonicity.
This is incompatible with the subpolynomial estimate.
\end{proof}

\subsection{An unconditional radical bound at every fixed spacing}

\begin{proposition}[A uniform exponent for the radical]\label{tr:deficit}
For every fixed positive integer $h$ and every triple counted by
$N_{\{0,h\}}(H)$,
\[
 \operatorname{rad}\bigl(bc(b+h)(c+h)\bigr)
 =\operatorname{rad}\bigl(abc(a+h)(b+h)(c+h)\bigr)
 \ll_h (abc)^{7/8}.
\]
In particular, if $a\le(bc)^{1/7-\tau}$ for some $\tau>0$, then
the left side is $O_h((bc)^{1-7\tau/8})$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{tr:deficit}]
Every prime of either row occurs in at least two entries, which
proves the equality. It also occurs in the singleton, the entry
whose exponent has sign opposite to the other two. Thus the
prime support of a row is both the support of its singleton and
the support of the product of its other two entries.

Relabel the three entries $x,y,z$, and write
\[
\begin{gathered}
 X=\log x,\qquad Y=\log y,\qquad Z=\log z,\qquad L=X+Y+Z,\\
 R=\log\operatorname{rad}\bigl(bc(b+h)(c+h)\bigr),\qquad D=L-R.
\end{gathered}
\]
All $O(1)$ terms below depend at most on $h$. Translation changes
any of $X,Y,Z$ by $O(1)$. We prove $L\le8D+O(1)$ by contradiction,
taking a sequence with $L-8D\to+\infty$. Pass to a subsequence
with the two singleton positions fixed among the nine choices.

\par\smallskip\noindent\textbf{Distinct singleton positions.}
Write the relations with positive integer exponents as
\[
 z^n=x^r y^s,\qquad (y+h)^m=(x+h)^u(z+h)^v.
\]
Bounding $R$ by the sum of the two row log radicals gives
\[
 R\le\min(Y+Z,X+2Y,X+2Z)+O(1).
\]
Hence $X\le D+O(1)$, $|Y-Z|\le D+O(1)$ and
$\min(Y,Z)\ge L/2-D-O(1)$.
If no prime occurs simply in $z$ and is absent from $x$, then
$\log\operatorname{rad}(z)\le X+Z/2$. It follows that
$D\ge Z/2-O(1)$ and $L\le6D+O(1)$, a contradiction since
$D$ is bounded below. A simple prime outside $x$ therefore gives
$n/s\in\mathbb Z_{>0}$ by taking valuations. If $n/s\ge2$,
every prime of $z$ outside $x$ occurs at least twice in $y$.
Consequently
\[
 L-D=R\le X+\tfrac32Y+O(1)
       \le \tfrac34(L+D)+\tfrac14 X+O(1),
\]
where $2Y\le L-X+D+O(1)$. This gives $L\le7D+X+O(1)
\le8D+O(1)$. Thus $n/s=1$. Interchanging the rows and exchanging
$y,z$ gives $m/v=1$ by the same estimates. This interchange replaces
$h$ by $-h$, leaves $R$ unchanged, and changes $L$ and $D$ by
$O_h(1)$. All entries remain positive, and these bounds are
independent of the sign of the translation. The first relation forces $z>y$ and the
second forces $y>z$.

\par\smallskip\noindent\textbf{Common singleton position.}
Write $z^n=x^r y^s$ and $(z+h)^m=(x+h)^u(y+h)^v$ with $x<y$.
Put $M=X+Y$, $d=Z-M$ and $d_+=\max(d,0)$. Each row log radical
is at most $\min(M,Z)+O(1)$, so $|d|\le D+O(1)$. For $e=0,h$,
let
\[
 E_e=\log((x+e)(y+e))-\log\operatorname{rad}((x+e)(y+e)).
\]
The other row contributes at most $\min(M,Z)+O(1)$ to $R$,
whence
\[
 0\le E_e\le M-R+\min(M,Z)+O(1)=D-d_++O(1).
\]
If a factor $w=x+e$ or $y+e$ has no simple prime absent from the
other factor, then $\log w\le2E_e$. Indeed at each prime of $w$
the order $j$ in the product is at least two and $j\le2(j-1)$.
For $w=y+e$ this would imply
\[
 L=2M+d\le4Y+d\le8D-8d_++d+O(1)\le8D+O(1).
\]
Thus simple primes yield $s/n,v/m\in\mathbb Z_{>0}$.

We claim $2Y-Z\to+\infty$. Otherwise pass to a subsequence on
which $2Y\le Z+O(1)$, so $4X\ge L-3d-O(1)$. If either $x+e$
lacks a simple prime absent from $y+e$, then
\[
 L\le4X+3d+O(1)\le8D-8d_++3d+O(1)\le8D+O(1).
\]
Otherwise $r/n,u/m$ are also positive integers. The four ratios
cannot all equal one, since $z=xy$ and $z+h=(x+h)(y+h)$ are
incompatible. A ratio at least two gives $Z\ge M+X-O(1)$,
hence $L\le4X+3d+O(1)\le7D+O(1)$. This proves the claim.

It follows that $s/n=v/m=1$ eventually, since a larger ratio
would give $Z\ge2Y-O(1)$. Both $z/y=x^{r/n}$ and
$(z+h)/(y+h)=(x+h)^{u/m}$ are rational powers of integers
which are rational, hence integral. But
\[
 0<\frac{z}{y}-\frac{z+h}{y+h}
   =\frac{h(z-y)}{y(y+h)}\le h\exp(Z-2Y)\longrightarrow0.
\]
This contradiction proves the radical bound. Substitution of
$a\le(bc)^{1/7-\tau}$ gives the last assertion.
\end{proof}

\section{Trace obstructions at unit spacing}\label{sec:trace}
We now set $s=1$ and use the notation $X^u=\prod_{i=1}^3 X_i^{u_i}$.
For the two rows write
\begin{equation}\label{eq:both}
          X^u=1,\qquad (X+1)^v=1
\end{equation}
with coordinatewise translation and primitive exponent vectors.
The \emph{singleton} in each relation is the coordinate with
exponent of sign opposite to the other two. Its zero set is the
union of the two other zero sets in that row whenever all three
coordinates are regular.
\subsection{The two special fibres}\label{sec:special}
Let $f,g,h$ be distinct nonconstant real polynomials, positive for
large positive argument and satisfying \eqref{eq:both} with all six
exponents nonzero. Relabel so that their degrees are $A\le B\le C$.
Every zero of a member of either row is a zero of another member of
the same row. At a zero of two coordinates the remaining coordinate
plus one is a root of unity, by the shifted relation. At a common
value $-1$ of two coordinates the remaining coordinate is a root
of unity. In particular, at the largest real zero of $fgh$, if one
exists, all three vanish. Indeed they are all nonnegative there.

For a polynomial $p$ of degree $d\ge1$, write $S_p$ for the distinct
complex roots of $p(p+1)$. Then
\begin{equation}\label{eq:roots}
 |S_p|\ge d+1,
\end{equation}
since the excess multiplicities use at most $d-1$ zeros of $p'$.
Two polynomials of the triple have equal values at each common point
of their sets $S_p$. Otherwise the third would be required to take
both values $0$ and $-1$.

\begin{lemma}[Normalization at the positive end]\label{lem:degrees}
We have $A<B<C$. After a positive rescaling of the parameter all
three polynomials are monic, and as $t\to+\infty$,
\begin{equation}\label{eq:close}
 g=f^{B/A}(1+O(t^{-A})),\qquad
 h=f^{C/A}(1+O(t^{-A})).
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:degrees}]
Reorder ties in increasing order of the eventual values.
The proof of Lemma~\ref{lem:distinct} through the normalization
uses only the two polynomial identities, positivity on this end,
and the derivative bound \eqref{eq:roots}. It gives independence
of $u,v$ and a monic normalization, without the assumption of an
integral specialization.

Taking logarithms in \eqref{eq:both}, the vector
$(\log f,\log g,\log h)$ has dot products $0$ and $O(t^{-A})$
with $u$ and $v$ respectively. Subtracting
$(\log f)(A,B,C)/A$ leaves a vector with zero first entry.
The other two entries are $O(t^{-A})$ by the invertible two by two
minor, proving \eqref{eq:close}.

If $A=B$ then $g-f$ is a nonzero constant, say $k>0$ after
interchanging $f,g$. At a root of $f$ we have $h=0$, so $1+k$
must be a root of unity, impossible. If $B=C$, then $\deg(g-h)
\le B-A$. The union $S_g\cup S_h$ is contained in $S_f$ together
with the zeros of $g-h$. Its size is at most $2A+B-A$. Thus their
intersection has at least $2(B+1)-(B+A)=B-A+2$ elements, all
zeros of $g-h$, again impossible.
\end{proof}

\subsection{Traces of coordinates and products}
For monic $P$ of degree $d$ put
$\mathcal T_P R(x)=\sum_{P(t)=x} R(t)$ with multiplicities.
For polynomial $R$ the trace is polynomial in $x$ by symmetry.

\begin{lemma}[Trace bounds]\label{lem:trace}
For $P=g,h$ of degree $d=B,C$ respectively, there is a real constant
$L_P$ such that
\begin{equation}\label{eq:exp}
 P=f^{d/A}\left(1+\frac{L_P}{f}+o(t^{-A})\right)
 \quad(t\to+\infty),\qquad
 \mathcal T_P f=-A L_P,\qquad 0\le A L_P\le d .
\end{equation}
For $e=0,1$ the trace
$\mathcal T_h((f+e)(g+e))$ is constant unless $A+B=C$,
in which case it has the form $Cx+\text{constant}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:trace}]
At infinity a monic polynomial of degree $k$ has a unique local
$k$th root with Laurent expansion $t+O(1)$. Use this choice throughout.
The first expansion in \eqref{eq:exp} follows from \eqref{eq:close}
by taking the Laurent coefficient of order $t^{-A}$ in the ratio.
With $z=P(t)^{1/d}$ it gives
\[
 f(t)=z^A-\frac{A}{d}L_P+O(z^{-1}).
\]
For large positive $x$, the $d$ solutions of $P(t)=x$ correspond
via the local inverse to $z=\zeta x^{1/d}$ with $\zeta^d=1$.
Since $A<d$, summation cancels $z^A$. The trace polynomial tends
to $-A L_P$ and hence is constant. At $P=0$, the values of $f+1$
are roots of unity, since another coordinate also vanishes. At
$P=-1$ the values of $f$ are roots of unity for the analogous
reason. Taking real parts at these two fibres bounds the constant
trace of $f$ between $-d$ and zero.

Now use $z=h(t)^{1/C}$. Equations~\eqref{eq:close} give
$(f+e)(g+e)=z^{A+B}+O(z^B)$ as Laurent expansions at infinity.
The trace of the error grows as $O(x^{B/C})=o(x)$. The leading
powers cancel unless $C$ divides $A+B$, possible only for
$A+B=C$, and then they sum to $Cx$. The claim follows by polynomiality.
\end{proof}

\begin{theorem}[Polynomial obstruction in every degree]\label{th:poly}
There are no three distinct nonconstant real polynomials, all
positive for large positive argument, satisfying \eqref{eq:both}
with all six exponents nonzero.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:poly}]
By Lemma~\ref{lem:degrees} use the monic normalization with $A<B<C$.
Write $p=A L_g/B$ and $q=A L_h/C$, both in $[0,1]$.
The logarithms of the two identities, compared to order $1/f$
using \eqref{eq:exp}, give
\[
 u_2 Bp+u_3 Cq=0,\qquad
 v_1 A+v_2 Bp+v_3 Cq=0.
\]
Indeed $\log(1+1/g)$ and $\log(1+1/h)$ are $o(1/f)$, whereas
$\log(1+1/f)=1/f+o(1/f)$. Since both vectors annihilate $(A,B,C)$,
we obtain
\[
 u_2 Bp+u_3 Cq=0,\qquad
 v_2 B(1-p)+v_3 C(1-q)=0 .
\]
If one of $p,q$ is zero then both vanish, contradicting $v_1\ne0$.
If one equals one then both equal one, contradicting $u_1\ne0$.
Also $p=q$ would force $u_1=0$. Thus $0<p,q<1$ and $p\ne q$.

Solving the degree and coefficient equations yields
\[
 -\frac{u_2}{u_3}=\frac{Cq}{Bp},\qquad
 -\frac{u_1}{u_3}=\frac{C}{A}\left(1-\frac{q}{p}\right).
\]
The analogous formulas for $v$ replace $(p,q)$ by $(1-p,1-q)$.
In particular the two singletons are different, and each is one
of the last two coordinates.

If $p>q$, the singletons are $h$ and $g+1$. At every root of $h$
the product $fg$ vanishes, and at every root of $h+1$ we have
$g=-1$. Therefore
\[
 (\mathcal T_h(fg))(0)=0,\qquad
 (\mathcal T_h(fg))(-1)=-(\mathcal T_h f)(-1)=Cq.
\]
By Lemma~\ref{lem:trace} the latter number must be either zero or
$-C$, a contradiction.

If $p<q$, the singletons are $g$ and $h+1$. Now
$R=(f+1)(g+1)$ vanishes at every root of $h+1$, and $g=0$ at
every root of $h$. Thus
\[
 (\mathcal T_h R)(-1)=0,\qquad
 (\mathcal T_h R)(0)=C(1-q).
\]
The latter number must be either zero or $C$, again impossible.
\end{proof}

\subsection{Two conjugate poles}\label{app:two}

\begin{proposition}[Fixed exponent relations]\label{th:two}
Each fixed pair of full-support exponent relations in
\eqref{eq:both} admits only finitely many counted triples.
In any sequence of distinct counted triples, the degrees of the
components containing them tend to infinity.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{th:two}]
Dividing either vector by its content preserves the relation on
positive integers. By Lemma~\ref{lem:fixed} and the proof of
Lemma~\ref{lem:siegel}, together with Theorem~\ref{th:poly}, it
suffices to exclude infinitely many counted points on one fixed
component whose smooth model is a rational projective line with
two conjugate points above infinity. These points have to be
real, since otherwise every coordinate is bounded on the compact
real locus.

Use a real parameter $t$ sending these poles to $0,\infty$, with
the counted points tending along a subsequence to $+\infty$.
Each coordinate is nonconstant by the divisor rank argument.
Its pole orders at the two points agree by conjugacy. Thus our
coordinates are real Laurent polynomials of positive pole orders
at both ends, all positive near $+\infty$. For a coordinate
$P$ of pole order $d$, write $S_P=P^{-1}(\{0,-1\})$. We have
\begin{equation}\label{eq:twop}
          2d\le |S_P|\le 4d .
\end{equation}
Indeed the two fibres have total multiplicity $4d$. The derivative
$P'$ has exactly $2d$ zeros in $\mathbb C^*$ with multiplicity,
as is seen on multiplying it by $t^{d+1}$. All shared-value rules
of Section~\ref{sec:special} hold in $\mathbb C^*$.

\par\smallskip\noindent\textbf{Proportional vectors.}
If $u,v$ are proportional, write the two identities as
\[
 p^n=q^a r^b,\qquad (p+1)^n=(q+1)^a(r+1)^b,\qquad
 a,b,n>0,\quad \gcd(a,b,n)=1,
\]
where $p,q,r$ are the coordinates. Order $q,r$ by increasing pole
order. Taking logarithms of the quotient near $+\infty$ shows
that $p$ and $q$ have the same order $A$, because
$n\log(1+1/p)=a\log(1+1/q)+b\log(1+1/r)$ has no cancellation
on the right. If $r$ has order $A$ as well, then $n=a+b$.
The strict convexity of $x\mapsto\log(1+\exp x)$ applied to
$\log q,\log r$ forces $q=r$ on the positive tail, impossible.
Write $C>A$ for the order of $r$. Every point of $S_r$ is
a zero of $p-r$. By~\eqref{eq:twop} and the pole bound for
$p-r$, equality $|S_r|=2C$ holds, all these zeros are simple,
and they exhaust the zeros of $p-r$. Moreover all zeros of $r'$
in $\mathbb C^*$ account for the excess multiplicities in the
two fibres. Thus
\[
               \frac{r(r+1)}{t r'}
\]
has the same simple zeros and poles of the same orders as $p-r$,
so the two functions are proportional. This is impossible. Indeed
$(p-r)/r$ tends to $-1$ at both poles, whereas $t r'/r$ tends
to $-C$ at zero and $C$ at infinity.

\par\smallskip\noindent\textbf{Independent vectors and tied orders.}
Order the coordinates as $f,g,h$ with pole orders $A\le B\le C$.
At the positive pole the logarithmic calculation of
Lemma~\ref{lem:degrees} applies to the leading terms and gives
\eqref{eq:close} after a positive rescaling.
For $P=g,h$ with order $d=B,C$ this implies
\[
             P^A/f^d=1+O(1/f).
\]
This identity of orders and the limit one hold at the conjugate
pole too, since the rational functions on the original model are
defined over $\mathbb Q$. If $A=B$, factor $(g/f)^A-1$ at $g/f=1$.
The remaining factor tends to $A\ne0$, so $g/f-1=O(1/f)$.
Thus $g-f$ has nonnegative order at the positive pole. Conjugation
preserves this inequality at the second pole since $g-f$ is defined
on the original rational model. It follows that $g-f$ is constant,
which is impossible as in
Lemma~\ref{lem:degrees}.

Suppose $A<B=C$. Dividing the expansions gives
$(g/h)^A-1=O(1/f)$, with $g/h\to1$ by positivity. Factoring gives
$g-h=O(h/f)$, of pole order at most $B-A$. Conjugation preserves
this order bound at the other pole. Let $Z$ be its zero set in
$\mathbb C^*$. We have
\[
 S_g\cup S_h\subseteq S_f\cup Z,\qquad
 S_g\cap S_h\subseteq Z,\qquad
 4B\le |S_g|+|S_h|\le |S_f|+2|Z|\le 4A+4(B-A).
\]
Equality forces $S_f\cap Z=\varnothing$, excluding a common
zero. Therefore $f,g,h$ remain positive on $(0,\infty)$, since
a largest positive zero of their product would be a common zero.
They all tend to $+\infty$ at either end.

But equality also forces $|S_g|=2B$. Thus every zero of $g'$
in $\mathbb C^*$ occurs over $0$ or $-1$. This contradicts the
existence of a positive minimum of $g$ in $(0,\infty)$.

\par\smallskip\noindent\textbf{Strict orders.}
Suppose $A<B<C$. At the positive pole define $L_P$ for $P=g,h$
as in Lemma~\ref{lem:trace}. These two coefficients are rational.
Indeed the logarithmic comparison at order $1/f$ gives
\[
 u_2 L_g+u_3 L_h=0,\qquad v_2 L_g+v_3 L_h=-v_1.
\]
Consequently the expansion
\[
 \frac{P^A}{f^d}=1+\frac{A L_P}{f}+o(1/f)
\]
holds at both poles by conjugation. Define $\mathcal T_P$ by summing
over all $2d$ points of the fibre with multiplicity. These traces
of Laurent polynomials are polynomials in the fibre value $x$.
Indeed the equation $t^d(P(t)-x)=0$ has nonzero constant and leading
coefficients independent of $x$, so the symmetric sums of powers of
the roots and of their reciprocals are polynomial in $x$.

Locally let $z=P^{1/d}$, so $1/z$ is a parameter at either pole.
For some $\lambda$ with $\lambda^d=1$ the preceding expansion gives
\[
              f=\lambda z^A-\frac{A}{d}L_P+o(1).
\]
Summing over $z^d=x$ near each pole yields
$\mathcal T_P f=-2A L_P$ by the same cancellation as before.
For $z=h^{1/C}$, at each pole and for $e=0,1$ we have
\[
           (f+e)(g+e)=\mu z^{A+B}+O(z^B)
\]
for a nonzero constant $\mu$. This follows by taking local roots
of the two quotient expansions. When $A+B=C$, the leading ratio
$fg/h$ tends to one at the positive pole, hence also at the other
pole, so $\mu=1$ in this case. Thus the product trace is constant
except when $A+B=C$, when it is $2Cx$ plus a constant.
All traces in the proof of Theorem~\ref{th:poly} are now doubled.
Dividing by two gives exactly the same special-fibre bounds,
singleton alternatives and contradictions. For any fixed degree
bound, Lemma~\ref{lem:fixed} leaves only finitely many pairs of
vectors. The first assertion therefore implies the second.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{th:two} proves the fixed-vector assertion. Choose
$D_0>1/\epsilon$ in Lemma~\ref{lem:high}. The contribution of
these high degrees is $O_\epsilon(H^\epsilon)$ because
$(\log(2H))^{32}=O_\epsilon(H^{\epsilon-1/D_0})$. All lower degrees
together give $O_\epsilon(1)$ by Lemma~\ref{lem:fixed} and
Proposition~\ref{th:two}. In particular the expansion of
Theorem~\ref{md:expansion} has no nonzero coefficient at $s=1$.
\end{proof}

\section{Conditional finiteness for two consecutive rows}\label{r2alt:sec}

We return to the two consecutive rows in Question~4 of~\cite{VZ}.
Write the conditions as
\begin{equation}\label{r2alt:problem}
        1<a<b<c,\qquad (a,b,c),\quad (a+1,b+1,c+1)
                        \quad\text{both full}.
\end{equation}
Theorem~\ref{th:main} applies without any conjectural assumption.
This section separates the additional conclusions under rational
$abc$ from those requiring a higher-dimensional hypothesis.

For $z=m/n\in\mathbb Q\setminus\{0,1\}$ in lowest terms, put
$h(z)=\log\max(|m|,|n|)$ and $\mathcal B(z)=mn(m-n)$. For an integer
$N\ne0$, write $\operatorname{rad}(N)=\prod_{p\mid N}p$.
\begin{hypothesis}[Product of marked lines]\label{hyp:prod}
Consider the following inequality for every $\epsilon>0$ outside
a proper algebraic subset of the plane depending on $\epsilon$,
with $z_1,z_2\in\mathbb Q\setminus\{0,1\}$,
\begin{equation}\label{r2alt:product}
 (1-\epsilon)(h(z_1)+h(z_2))
 \le\log\operatorname{rad}(\mathcal B(z_1)\mathcal B(z_2))+O_\epsilon(1).
\end{equation}
\end{hypothesis}
For the divisor $D$ of the six coordinate fibres over $0,1,\infty$
on $(\mathbb P^1)^2$ we have $K+D\sim(1,1)$. The rational
truncated inequality with ample class $(1,1)$ counts a prime once
even when both coordinates reduce to marks. At a rational point
this yields \eqref{r2alt:product}, since the primes of contact
are precisely those dividing the product of the two $\mathcal B$
values. Compare the proposed Theorem~A in~\cite{Vo} and the
formulation in~\cite[Statement~24]{Guide}. We use the displayed
inequality as an explicit hypothesis.
It implies rational $abc$. Fix a rational second coordinate on a
line not contained in the exceptional set and substitute $z_1=A/C$
for a primitive sum $A+B=C$. Absorb the fixed second radical and
the finitely many exceptional ratios into the constant, then let
the loss vary.

\begin{theorem}[Two-row bounds and conditional finiteness]\label{r2alt:main}
Assume rational $abc$. There are constants $\eta,\delta>0$ and $C$
such that every solution of~\eqref{r2alt:problem} satisfies
$a\ge c^\eta$ and at least one of its two primitive relations
has sup norm at most $C$. Moreover each fixed algebraic curve in
the space of triples contains only finitely many solutions.
All sufficiently large solutions satisfy
\begin{equation}\label{r2alt:gap}
 \operatorname{rad}\bigl(b(b+1)c(c+1)\bigr)\le (bc)^{1-\delta}.
\end{equation}

Assume~\eqref{r2alt:product}. Then there are only finitely many
solutions of~\eqref{r2alt:problem}.
\end{theorem}

Proposition~\ref{tr:deficit} uses the larger reference product
$abc$ with an explicit saving for all spacings. Here
\eqref{r2alt:gap} uses only $bc$, even when the first entry is a
positive proportion of $c$. The first two bounds of Theorem~\ref{r2alt:main}
use no finiteness theorem for fixed relations.
The assertion about curves uses that theorem. Thus under ordinary
$abc$ any infinite family would have a subsequence Zariski dense
on one of finitely many surfaces of the form
$\prod_i(x_i+e)^{v_i}=1$, $e\in\{0,1\}$. We will use the
two-dimensional inequality only at $(-b,-c)$ on such a subsequence.

\subsection{Separation of the prime supports}
Assume rational $abc$. Take any infinite sequence of distinct solutions, passing to
subsequences throughout. Set $T=\log c$ and let
\[
 A=\lim\log a/T,\quad B=\lim\log b/T,\qquad
 R_e=\lim T^{-1}\log\operatorname{rad}((a+e)(b+e)(c+e)),
 \qquad e=0,1.
\]
In a full row each prime divides at least two entries. In particular
it divides the entry whose exponent has sign opposite to the
other two. We call this the singleton. Thus $R_e\le\min(1,A+B)$.
A prime common to the two rows would occur in at least two
columns of each row. These sets of columns intersect, forcing
the prime to divide consecutive integers. Thus the rows have
disjoint prime support. Rational
$abc$ applied to $c,c+1$ gives $1\le R_0+R_1$, so $B>0$.

Use the notation $\rho(z)=\log\operatorname{rad}(mn)$
for a nonzero rational $z=m/n$ in lowest terms. Call a nonzero
rational small if its height is $o(T)$. Fixed sums, products and
quotients of small quantities, when nonzero, are small. A rational
power of a positive integer, when rational, is an integer or
its reciprocal. Thus for such a power $h(z)=|\log z|$.

\begin{lemma}[Radical cost of proximity]\label{r2alt:proximity}
Suppose $z$ is a positive rational varying with the sequence,
$h(z)=O(T)$, $z\ne1$ and $|1-z|\le\exp(-\lambda T+o(T))$
for a fixed $\lambda>0$. Under rational $abc$ one has
$\rho(z)\ge\lambda T-o(T)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:proximity}]
In lowest terms $|m-n|\le\exp(h(z)-\lambda T+o(T))$.
Apply $abc$ to $m,n,m-n$ and bound the log radical of the last
term by its log absolute value. Divide by $T$ and then let the
loss in $abc$ tend to zero.
\end{proof}

For each row its relation vector can be taken fixed or of norm
tending to infinity. Call the latter row varying.
\begin{lemma}[Concentration of the valuation vectors]\label{r2alt:concentrate}
For a varying
row with entries $X_i$, there is a fixed primitive nonnegative
integral vector $q$ supported on at least two indices such that
\begin{equation}\label{r2alt:dir}
     \sum_{p:\,(v_p(X_i))_i\notin\mathbb Q q}\log p=o(T).
\end{equation}
Here one may pass to a subsequence. Then $R_e\le B$. If $R_e>0$,
the primitive relation of this row annihilates $q$ eventually.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:concentrate}]
Indeed, two independent valuation vectors bounded by $K$ would
bound the primitive relation by $2K^2$ by taking their cross product.
The total weight of primes with maximum valuation $>K$ is at most
$(3T+O(1))/K$. If $R_e>0$, one bounded nonzero vector persists
on a subsequence. Take its primitive direction. For each fixed
$K$ all vectors bounded by $K$ are eventually on this line.
Letting $K\to\infty$ gives~\eqref{r2alt:dir}. If $R_e=0$
any such direction works. In particular $R_e\le B$ for a varying
row, since some fixed entry among the smaller two contains all
primes on this line. When $R_e>0$, each relation annihilates
$q$ exactly, after discarding finitely many terms.
\end{proof}

\subsection{A lower bound for the smallest entry}
\begin{lemma}[The smallest entry]\label{r2alt:lower}
There exists $\eta>0$ such that $a\ge c^\eta$ for all
solutions of \eqref{r2alt:problem}.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:lower}]
Suppose $A=0$. In each row the primes outside the common support
of the two larger entries have log weight $o(T)$, since they
divide the smallest entry. Consequently $R_e\le B$. We can choose
fixed coprime positive integers $i,j$ and fixed coprime positive
integers $k,l$ such that
\[
        U=b^j/c^i,\qquad V=(b+1)^l/(c+1)^k,
        \qquad\rho(U)+\rho(V)=o(T).
\]
Indeed, for the first row with $R_0>0$, almost all prime weight
lies on the direction $(0,i,j)$. For a varying row use
\eqref{r2alt:dir}. For a fixed row use the fixed relation on
the last two valuations at primes absent from $a$. For $R_0=0$
any positive $i,j$ suffice. The second row is identical.

Write $D=jk-il$. The two quantities
\[
   \frac{U^k}{V^i b^D}
       =\left(\frac{c+1}{c}\right)^{ik}
        \left(\frac{b}{b+1}\right)^{il},
   \qquad
   \frac{U^k}{V^i(b+1)^D}
       =\left(\frac{c+1}{c}\right)^{ik}
        \left(\frac{b}{b+1}\right)^{jk}
\]
are within $\exp(-BT+o(T))$ of one. Neither equals one since
equality would identify a power product in the first row with
one in the second, forcing both to be one by disjoint support
and contradicting pair independence. By
Lemma~\ref{r2alt:proximity}, $D\ne0$ and $R_0=R_1=B$.
Indeed the respective $\rho$ bounds from the left sides are
$R_0 T+o(T)$ and $R_1 T+o(T)$, both $o(T)$ if $D=0$.
Thus $i=k=1$ by the size of $b$, and $j,l\le1/B\le2$.
They are different, so $B=1/2$ and $\{j,l\}=\{1,2\}$.

Name the row with direction $(0,1,1)$ as $x,y,z$ and the other
as $x+s,y+s,z+s$ with $s=\pm1$. Orthogonality of each relation
to its direction makes
\[
             E=z/y,\qquad F=(y+s)^2/(z+s)
\]
rational powers of $x,x+s$ respectively. Thus $E>1$ is integral
and $F$ is small since $\log F=o(T)$. Now
$EF=y+2s+(1-sF)/y$. If $F=m/n$ in lowest terms, multiplication
by $n$ shows $y\mid n-sm$ because $mE$ is integral. Since
$|n-sm|\le\exp(o(T))$ and $\log y\sim T/2$, we get $n=sm$,
impossible by positivity for $s=-1$ and by pair independence for
$s=1$.

This rules out $A=0$ and proves the claimed uniform lower bound
by contradiction, decreasing $\eta$ for any finite exceptions.
\end{proof}

\subsection{One relation lies in a finite set}
\begin{lemma}[One bounded relation]\label{r2alt:bounded}
The smaller of the two sup norms of the primitive relations is
bounded uniformly over the solutions of \eqref{r2alt:problem}.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:bounded}]
If both rows vary, let $u\in\mathbb Z^3\setminus\{0\}$ be
perpendicular to their two directions. Put $x=(a,b,c)$ and
\[
             Z=\prod_{i=1}^3(1+1/x_i)^{u_i}.
\]
Then $h(Z)=O(T)$ and $\rho(Z)=o(T)$ by~\eqref{r2alt:dir}
in each row. But $|Z-1|\le\exp(-AT+o(T))$ with $A>0$.
Lemma~\ref{r2alt:proximity} forces $Z=1$ eventually.
Disjoint support gives $x^u=(x+1)^u=1$, where the shift is
coordinatewise. The two primitive relations are therefore fixed,
a contradiction. Taking a sequence on which the smaller of the
two norms tends to infinity proves the asserted uniform bound.
\end{proof}

By Lemma~\ref{r2alt:bounded} and Proposition~\ref{th:two},
an infinite family has a subsequence on which one row $x$ varies
and the other $w=x+s$ satisfies $w^v=1$ for a fixed primitive
$v$, $s=\pm1$. The surface in the $w$-coordinates is an irreducible
two-dimensional torus, since $v$ is primitive. No component $v_i$
is zero. Every pair of coordinates has dominant projection.
Choose a subsequence generic on its irreducible closure, meaning
that it meets each proper closed subset of that closure only
finitely often. Among closed subsets over $\overline{\mathbb Q}$
containing infinitely many sequence points, choose an irreducible
one of least dimension. Every proper closed subset meets the
sequence in only finitely many points, by minimality. Every
Galois conjugate contains the same rational points, so the
intersection with each conjugate contains infinitely many and
must equal the chosen variety. It is therefore defined over
$\mathbb Q$. Its dimension is one or two. In dimension two the
closure inside the torus equals that torus.

\subsection{The possible missing zero on an integral curve}
Suppose the closure is a curve. On its smooth projective model
all three coordinates are nonconstant by Lemma~\ref{r2alt:lower}.
The proof of Lemma~\ref{lem:siegel} applies up to the analysis
of the poles, using only infinitely many integral points.
Thus the model is $\mathbb P^1$ over $\mathbb Q$, with one
rational pole or two conjugate poles. In the latter case each
coordinate has both poles, of equal order at the two points.

\begin{lemma}[Missing zeros on a curve]\label{r2alt:missing}
At all but at most one geometric zero of the varying coordinates,
the vector of their local orders is proportional to the direction
$q$ of Lemma~\ref{r2alt:concentrate}. If an exception occurs it
is rational and the coordinates have only one pole.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:missing}]
Write $X_i$ for the varying row as functions on the parameter line
and $Y_i=X_i+s$ for the fixed row. Mark the $N$ distinct geometric
zeros of the $X_i$ and their $r=1$ or $2$ poles. For a parameter
of log height $h$, each function of degree $m$ as a rational map
has height $mh+O(1)$, so $T\asymp h$. The sum of $\log p$ over
primes at which the parameter reduces to any mark is at least
\[
                      (N+r-2)h-o(h).
\]
Here we need the nonsplit version of the Belyi construction in
Lemma~\ref{md:manyrad}, cf.~\cite{Langevin}. Begin with the finite
Galois-invariant set consisting of all marks and $\infty$. If its
nonrational part $S$ is nonempty, compose with
$P(T)=\prod_{\alpha\in S}(T-\alpha)\in\mathbb Q[T]$ and replace
the set by its image together with the critical values of $P$.
Rational points remain rational and $P(S)=\{0\}$, so at most
$|S|-1$ nonrational points remain, from the roots of $P'$.
Iteration terminates. The rational construction in the proof of
Lemma~\ref{md:manyrad} then gives a polynomial sending the finite
images to $0,1$ (adjoin two rational points first if necessary).
By the chain rule the composite is a Belyi map of degree $d_0$
over $\mathbb Q$ taking the marks to $0,1,\infty$.
The full inverse image of these three values
has $d_0+2$ geometric points by Riemann--Hurwitz.
Apply $abc$ at the image of the parameter, of height $d_0 h+O(1)$.
Outside finitely many bad primes the resulting contacts lie in
this inverse image. Each Galois orbit of size $k$ contributes
at most $kh+O(1)$ by evaluating its homogeneous defining polynomial
at coprime coordinates. Subtract the bound for the extra points.

Contacts with poles contribute $O(1)$ by integrality, since away
from the fixed bad primes any such contact makes a coordinate
nonintegral. Call a zero missing if
the vector of the local orders of the three $X_i$ there is not
proportional to $q$. Its entire Galois orbit contributes only
$o(h)$ by~\eqref{r2alt:dir}. Indeed away from finitely many primes
the marks remain disjoint over a splitting field, and each
function at a mark is a unit times the corresponding power of a
local parameter. The specialized orders are thus common positive
multiples of the geometric orders. The residue characteristic can
be taken unramified in the fixed splitting field.
If $M$ geometric zeros are missing, the remaining zero orbits give
at most $(N-M)h+O(1)$, hence $N+r-2\le N-M$ and $M\le2-r$.
If $M=1$, this point is rational by Galois invariance, $r=1$,
and every other zero orbit of size $k$ contributes $kh+o(h)$,
since the sum must attain its upper bound to order $o(h)$.
\end{proof}

\subsection{Polynomial identities on the curve}
\begin{lemma}[Factorization of the varying coordinates]\label{r2alt:normal}
In the curve case there is a rational parameter giving the
factorization \eqref{r2alt:factor} below, with $p,q$ independent
and $u\cdot q=0$ for each varying relation $u$ on a tail of
the sequence. If $m_i=\deg X_i$, then $\min_i m_i\le d$ and the
leading coefficients cannot all be $C^{m_i}$ for a common $C>0$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:normal}]
The divisors of the varying coordinates $X_i$ cannot have rank
one. The rank-one exclusion in Lemma~\ref{lem:fixed} requires
only a relation on the translated functions $Y_i=X_i+s$, with
$s=\pm1$, and one specialization at distinct positive values.
Both hold here. In particular the signs of the powers in a
rank-one representation would agree by comparing poles, and
a primitive root in the largest fibre gives the same contradiction.

Without a missing zero, all finite zero orders would lie on
$\mathbb Q q$. The pole orders would also lie on this line by
degree zero of each divisor and equal orders at conjugate poles.
This would give rank one. By Lemma~\ref{r2alt:missing} the
coordinates are therefore polynomials in a rational parameter
$t$ with the missing zero at $t=0$ and the pole at infinity.
They have the form
\begin{equation}\label{r2alt:factor}
 X_i=c_i t^{p_i} F(t)^{q_i},\qquad
 c_i\in\mathbb Q_{>0},\quad F\in\mathbb Q[t]\ \text{monic},\quad
 d=\deg F\ge1,\quad F(0)\ne0 .
\end{equation}
Here $p_i,q_i$ are nonnegative integers and $p,q$ are independent.
Indeed orient $t$ toward positive infinity. The common direction
of the orders away from zero is primitive, so the corresponding
multiplicities define $F$ over $\mathbb Q$. At least one such
zero exists, and the direction occurs in actual valuations by the
full truncated contribution. The vector $q$ thus has at least two
positive entries, and the varying primitive relation $u$ satisfies
$u\cdot q=0$.

Set $m_i=p_i+dq_i$. The leading comparison for $Y^v=1$ gives
$v\cdot m=0$ and $\prod c_i^{v_i}=1$. We have $v\cdot q\ne0$,
since otherwise $X^v=1$ identically, contrary to variation.
The same contradiction occurs if $c_i=C^{m_i}$ for a common
positive $C$, by taking an integral vector perpendicular to both
$p$ and $q$. Even a relation with a zero coefficient is impossible
by pair independence. At positive infinity the exact identity
\begin{equation}\label{r2alt:infty}
 \frac{F(t)}{t^d}=\prod_i(1+s/X_i)^{-v_i/(v\cdot q)}
\end{equation}
implies $\min_i m_i\le d$. Otherwise the right hand side would be
$1+O(t^{-d-1})$, whereas the coefficient of $t^{-d}$ on the
left is $F(0)\ne0$.
\end{proof}

\begin{lemma}[Three positive entries]\label{r2alt:three}
In the factorization of Lemma~\ref{r2alt:normal} the direction
$q$ cannot have all three entries positive.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:three}]
Suppose $q_i>0$ for every $i$. Then the minimum is $d$. By
\eqref{r2alt:infty} all intermediate coefficients of $F$ vanish,
so $F=t^d+K$ with $K\ne0$.
Choose $p_1=0$, $q_1=1$. If both other $p_i$ are positive,
evaluation at zero gives $Y_1(0)=\pm1$, hence $c_1K=-2s$.
At a root of $Y_1$, $|t|^d=|F|=1/c_1$, and one other $Y_i$
vanishes. It follows that $c_i=c_1^{m_i/d}$ for this index and
then also for the last index by the leading comparison, impossible.

Otherwise there are exactly two zero $p_i$. Write
$z=X_1=c_1F$, $X_2=Lz^m$ with $m\ge1$, $L>0$ rational and
$L\ne1$, and $p_3>0$. If $m=1$, swap the first two coordinates
if necessary to take $L>1$. The fibres $Y_1=0$ and $Y_2=0$
are disjoint, since at $z=-s$ the equation $Lz^m=-s$ forces
$L=1$, which is excluded by pair independence. Both must be
covered by $Y_3=0$, and $Y_3$ is
the singleton of the fixed relation (each of the other two
vanishes where the remaining one does not). Neither fibre contains
$t=0$, as $Y_3(0)=s$. Their zeros are simple. Thus
\[
        X_3=(z+s)^\alpha(Lz^m+s)^\beta-s,\qquad
                         \alpha,\beta\in\mathbb Z_{>0}.
\]
The multiplicities are integral by taking orders at these simple
zeros, and the leading constant is fixed by positivity.
Since $t^d=(z-z_0)/c_1$ with $z_0=c_1K$, expression
\eqref{r2alt:factor} gives $d\mid p_3$, by invariance under the
$d$th roots of unity. Hence
\[
        X_3=L^\beta z^{q_3}(z-z_0)^l,\qquad l=p_3/d\ge1 .
\]
At the numerical specializations $u_1+mu_2+q_3u_3=0$, so
$(z-z_0)^{lu_3}L^{u_2+\beta u_3}=1$.
In particular $z-z_0\to+\infty$ is a rational power of $L$.

If $m>1$, comparing the linear coefficient at $z=0$ gives
$q_3=1$ and $L^\beta |z_0|^l=\alpha$. Comparing the coefficient
below the leading one gives $-lz_0=s\alpha$. Since
$l=\alpha+m\beta-1>\alpha$, we have $L>1$. Thus in every case
$L>1$. A sequence of positive rational powers of $L$ tending
to infinity with bounded denominator is possible only when $L$
is an integer, by taking the valuation at any denominator prime.
Then $z-z_0$ is integral, giving $z_0\in\mathbb Z$. At $z=z_0$
the two factors $z_0+s$ and $Lz_0^m+s$ must both be $\pm1$.
Since $z_0\ne0$ this gives $|z_0|=2$ and $L2^m=2$, impossible.
\end{proof}

\begin{lemma}[Two positive entries]\label{r2alt:two}
The direction $q$ in Lemma~\ref{r2alt:normal} cannot have exactly
two positive entries either.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:two}]
Relabel so that $q_1=0$ and $q_2,q_3>0$. Then
$X_1=C t^\ell$, $\ell\ge1$. At each root of $F$,
$X_1+s$ is a root of unity since $Y_2=Y_3=s$. With $y=1/t$
and $z=(s/C)y^\ell$, it follows that
\begin{equation}\label{r2alt:circle}
 \operatorname{Re}z=-1/2,\qquad
-1/z=1-\zeta,\qquad \zeta=1+sCt^\ell .
\end{equation}
Here $\zeta=s(X_1+s)$ is a root of unity different from one.
We show first that $\ell\le d$ implies $\ell\mid d$.
Write $P(y)=y^d F(1/y)$. By~\eqref{r2alt:infty}, since
$m_2,m_3\ge d$, all terms below degree $d$ agree with those of
$(1+z)^\lambda$, where $\lambda=-v_1/(v\cdot q)$ is rational.
Suppose $\ell\nmid d$ and put
\[
 g=\gcd(d,\ell),\quad M=\ell/g\ge2,\quad N=d/g,\quad
 k=\lfloor N/M\rfloor\ge1.
\]
Then $P(y)=B(z)+K y^d$, where
$B(z)=\sum_{j=0}^k\binom{\lambda}{j}z^j$ and $K\ne0$.
Taking the product over the $M$ choices of $y^g$ for fixed $z$
gives
\[
       U(z)=B(z)^M+D z^N,\qquad D=-(-K)^M(C/s)^N\ne0.
\]
All its roots satisfy~\eqref{r2alt:circle}. Since $U(0)=1$, its
coefficients are rational algebraic integers by the last part
of~\eqref{r2alt:circle}. In particular $U\in\mathbb Z[z]$.
Conjugate pairs and real roots give $D>0$. Its coefficient of
degree $N-1$ is $ND/2$ by the sum of roots. Thus $N=kM+1$,
and $\binom{\lambda}{k}^M$ is a nonzero integer. This forces
$\lambda$ integral, as any denominator prime would persist
in the binomial coefficient. Moreover $0<M\lambda=U'(0)\le2N$
by the sum of the numbers $1-\zeta$. Consequently $k\le\lambda\le N$.

The roots are invariant with multiplicity under $z\mapsto-1-z$,
so $U(-1-z)=(-1)^N U(z)$. Put $b=\binom{\lambda-1}{k}$.
From $B(-1)=(-1)^k b$ we get $D=1+b^M$. If $\lambda=k$,
then $D=1$ and $ND/2=\binom{\lambda}{k}^M=1$, impossible.
If $\lambda>k$, logarithmic differentiation of the binomial
polynomial at $-1$ gives $B'(-1)/B(-1)=-\lambda k/(\lambda-1)$.
The derivative of the symmetry identity at zero yields
\[
 M\lambda=ND-\frac{M\lambda k}{\lambda-1}b^M
     =N+\left(1-\frac{Mk}{\lambda-1}\right)b^M\le N,
\]
contrary to $M\lambda\ge M(k+1)>N$.

When $\ell\mid d$, $P$ is a polynomial of degree $d/\ell$ in $z$.
Its constant term is one and its roots satisfy~\eqref{r2alt:circle},
so by the same symmetry $|P|=1$ at $z=-1$. At any zero of
$Y_1$ this means $|F|=|t|^d$ and $|t|=C^{-1/\ell}$.
Another $Y_i$ vanishes there, giving $c_i=C^{m_i/\ell}$.
Since the remaining exponent in $v$ is nonzero, the leading
comparison forces the same for the last index, contrary to
Lemma~\ref{r2alt:normal}.

Finally suppose $\ell>d$. The minimum degree condition forces,
after relabelling, $X_2=c_2 F$ and $F=t^d+K$.
At all $d$ roots of $F$, $s C t^\ell$ has strictly negative
real part since $1+s C t^\ell$ is a root of unity different
from one. Summing over these roots shows $d\mid\ell$. Write
$k=\ell/d\ge2$, $w=-t^d/K$. Since $X_1$ is real at $w=1$,
we have $X_1=-2s w^k$ and $X_2=c_2 K(1-w)$.
The fibres $Y_1=0$ and $Y_2=0$ are disjoint since a common root
would give a rational $w$ with $w^k=1/2$. Thus $Y_3$ is again
the singleton. If $p_3=0$, both $X_2,X_3$ are constant multiples
of powers of $F$. A zero of $Y_2$ would give $X_2=-s$ and
$X_3=-s$ because $Y_3$ is the singleton. Taking absolute values
in $X_3=(c_3/c_2^{q_3})X_2^{q_3}$ gives $c_3=c_2^{q_3}$,
contradicting pair independence. If $p_3>0$, then evaluation at zero
gives $c_2K=-2s$, so $Y_2=s(2w-1)$. The disjoint fibres are
simple, giving $Y_3=Y_1^\alpha Y_2^\beta$ with positive integral
$\alpha,\beta$. At $w=0$ the derivative of this product is nonzero,
and at $w=1$ its logarithmic derivative is $2k\alpha+2\beta>0$.
It follows that $X_3=Y_3-s$ has a simple zero in $w$ at both
zero and one. By~\eqref{r2alt:factor} this means $p_3=d$ and
$q_3=1$. But $2=\deg_w X_3=k\alpha+\beta\ge3$.
\end{proof}

\begin{proposition}[Exclusion of curves]\label{r2alt:curves}
Assume rational $abc$. Every fixed algebraic curve contains only
finitely many solutions of \eqref{r2alt:problem}. Any infinite
sequence of distinct solutions has a subsequence generic on a
fixed translated torus as above, with generic projection onto
each coordinate plane.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r2alt:curves}]
Choose the minimal closure after Lemma~\ref{r2alt:bounded}.
If its dimension is one, Lemmas~\ref{r2alt:missing}
and~\ref{r2alt:normal} give a factorization with at least two
positive entries of $q$, contrary to Lemmas~\ref{r2alt:three}
and~\ref{r2alt:two}. The closure must have dimension two.
An infinite subset of a fixed curve would instead have given
dimension at most one. Each pair projection of the torus is
dominant because the omitted exponent is nonzero. Thus the
inverse image of any proper closed subset of a coordinate plane
is proper on the torus, proving the genericity assertion.
\end{proof}

\subsection{The strict radical bound on a surface}
\begin{lemma}[The limiting equality]\label{r2alt:saturation}
Failure of~\eqref{r2alt:gap} for every $\delta>0$ gives a
sequence as in Proposition~\ref{r2alt:curves} with limiting
normalized log radicals $B$ for the varying row and one for the
fixed row. The singleton of the fixed row has log size
$T+o(T)$, and its repeated prime powers contribute $o(T)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:saturation}]
Continue to assume only rational $abc$. If~\eqref{r2alt:gap} fails
for every $\delta>0$, take a sequence tending to infinity for which
the ratio of the log radical in~\eqref{r2alt:gap} to $\log(bc)$
has lower limit at least one. Pass to a subsequence as above,
generic on a torus. Write the varying row in increasing order as
$x_1,x_2,x_3$, with fixed row $w_i=x_i+s$.
Since $\operatorname{rad}(b(b+1)c(c+1))$ divides the product
of the two row radicals, $1+B\le R_0+R_1$. The reverse
inequality follows from Lemma~\ref{r2alt:concentrate} and the
singleton bound on the fixed row.
Thus the varying row has log radical $BT+o(T)$ and the fixed row
has log radical $T+o(T)$. The singleton in the fixed row contains
all its primes. It consequently has log size $T+o(T)$ and is
squarefree up to a factor of log size $o(T)$. In particular the
sum of the valuations times $\log p$ over primes occurring to
order at least two in the singleton is $o(T)$.
\end{proof}

For the next two lemmas suppose this sequence exists.
Retain $x_1<x_2<x_3$ for the varying row and $w_i=x_i+s$ for
the fixed row, where $s=\pm1$.
\begin{lemma}[A common divisor in all three columns]\label{r2alt:allq}
The direction $q$ of the varying row cannot have full support.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:allq}]
Suppose that every $q_i$ is positive. All primes on the
direction then divide all three entries. Their common log weight
is $BT+o(T)$, so $A=B$. Set
$D=\gcd(x_1,x_2,x_3)$. Since $\log D=BT+o(T)$, reduction of the
fixed relation modulo $D$ gives $s^{\sum v_i}=1$. Expansion
modulo $D^2$ gives
\[
                         D^2\mid\sum v_i x_i .
\]
Inverses are allowed since all $w_i$ are units modulo $D^2$.
The sum is nonzero generically because the coordinate characters
and the constant character on the torus are distinct and linearly
independent. Hence $2B\le1$. Since the fixed row has $1\le A+B$,
we obtain $A=B=1/2$. Its singleton is $w_3$. The support of
$w_1w_2$ has log weight $T+o(T)$. Thus each of $w_1,w_2$ has a
simple prime absent from the other and simple in $w_3$.
Taking valuations in the fixed relation gives $w_3=w_1w_2$.

For $s=-1$, reduction of $w_3=w_1w_2$ modulo $D$ gives
$-1\equiv1\bmod D$, impossible as $D\to\infty$. For $s=1$, put
$x_1=g u$, $x_2=g v'$ with $g=\gcd(x_1,x_2)$. Then
\[
 x_3=gQ,\qquad Q=g u v'+u+v',\qquad \gcd(Q,uv')=1 .
\]
Here $u,v'$ are small and $\log\operatorname{rad}(g)=T/2+o(T)$.
Since $\log(uv'(u+v'))=o(T)$, some prime of $g$ lies outside
$uv'(u+v')$. It does not divide $Q$, hence occurs with the same
order in all three entries. Hence the exponent sum of the varying relation is zero.
Cancelling $g$ would make $Q>1$ supported on the primes of $uv'$,
a contradiction.
\end{proof}

We say a coordinate is supported when $q_i>0$.
\begin{lemma}[Equal largest growth rates]\label{r2alt:equalB}
If $q$ is supported on two entries then $B<1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2alt:equalB}]
The unsupported entry has log radical $o(T)$. A supported entry
of log size $BT+o(T)$ has exponent one in $q$ and full log
radical $BT+o(T)$ since it contains all the prime weight on the
line. If both supported entries have that size, their ratio is
small because their gcd has the same log size. Their relation
exponents are opposite, so this ratio is a rational power of
the unsupported entry.

First suppose $B=1$ and denote the supported pair by $x_i<x_j$,
the remaining coordinate by $x_k$. Then $E=x_j/x_i$ is a small
integer greater than one. Since $\gcd(w_i,w_j)\mid E-1$,
these two entries share only $o(T)$ prime weight. If one were
the singleton, it would share $T+o(T)$ prime weight with $w_k$.
Both it and $w_k$ then have log size $T+o(T)$ and share a prime
simple in each and absent from the remaining entry. Their fixed
exponents must be opposite and equal in magnitude. The fixed
relation would force the log size of the remaining entry to be
$o(T)$, impossible. Hence $w_k$ is the singleton, and $A=1$.

Write $w_k=w_i^\alpha w_j^\beta$ with fixed positive rational
$\alpha,\beta$. Both $w_i,w_j$ have prime weight bounded below by
a positive multiple of $T$ since their valuations are bounded by
a fixed multiple of those of $w_k$, whose repeated prime factors
contribute $o(T)$. Each therefore has a prime absent from the
other and simple in $w_k$. Taking valuations shows
$\alpha=1/m$, $\beta=1/n$ with positive integers $m,n$.
Comparison of log sizes gives $1=1/m+1/n$, whence $m=n=2$.
Writing $X=x_i$ gives
\[
       x_k(x_k+2s)=X(EX+s(1+E)).
\]
The gcd of $X,x_k$ has log size $o(T)$ since $X$ has full
radical and $x_k$ has log radical $o(T)$. Therefore
$F=(x_k+2s)/X$ has small denominator, and is small since
$\log F=o(T)$. The identity
$(F^2-E)X=s(1+E+2F)$ is impossible. The right side is nonzero,
and solving for $X$ would give small height.
\end{proof}

\begin{proposition}[Strict radical deficit]\label{r2alt:deficit}
Assume rational $abc$. For some $\delta>0$, all sufficiently
large solutions satisfy \eqref{r2alt:gap}.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r2alt:deficit}]
If the claim fails, take the sequence of Lemma~\ref{r2alt:saturation}.
By Lemmas~\ref{r2alt:allq} and~\ref{r2alt:equalB} only two
entries are supported and $B<1$. The fixed singleton is now $w_3$.
Each of $w_1,w_2$ has a prime absent from the other and simple
in $w_3$, since neither can account for all its prime weight.
As above,
\[
         w_3=w_1^{1/m}w_2^{1/n},\qquad
         1=A/m+B/n,\qquad m,n\in\mathbb Z_{>0}.
\]
At least one of $m,n$ equals one since $B<1$.

If the supported pair is $x_1,x_2$, then $A=B$. Relabel the
pair if needed so that $m=1$. Write $w_2=V^n$, $w_3=w_1 V$
with $V$ an integer, since $V=w_3/w_1$ is rational. The ratio
$E=x_2/x_1$ is small. The equality
\[
             E x_3=V^{n+1}+s((E-1)V-E)
\]
has $\rho(E x_3)=o(T)$ and $h(V)=BT/n+o(T)$. Its last term is
nonzero, since $E\ne1$ and $V$ is not small.
If $n>1$, the rational number $E x_3/V^{n+1}$ is within
$\exp(-n h(V)+o(T))$ of one and has $\rho$ at most $h(V)+o(T)$,
contrary to Lemma~\ref{r2alt:proximity}. For $n=1$ complete
the square,
\[
        (2V+s(E-1))^2=4E x_3+(E-1)^2+4sE .
\]
The final two terms sum to a nonzero small number since
$(E-1)^2+4sE$ has no positive rational root. Dividing the square
by $4E x_3$ gives proximity $\exp(-2h(V)+o(T))$ with $\rho$
at most $h(V)+o(T)$, the same contradiction.

Finally suppose $x_3$ is supported. Write $x,y,z$ for the
unsupported entry, the other supported entry and $x_3$ respectively.
Their limiting log sizes in units of $T$ are $A,B,1$ even if
the first two names are interchanged, since a supported entry
must have limiting size at least $B$. We have
$\rho(x)=o(T)$, so $\rho(x+s)=AT+o(T)$ by $abc$.
The reciprocal exponent of $x+s$ in the formula for $w_3$
must be one. Indeed a positive proportion of the prime weight
of $w_3$ occurs simply there and is absent from $y+s$, and
almost every such prime is simple in $x+s$ as well.
Consequently
\[
       U=x+s,\quad y+s=V^n,\quad z+s=UV,\quad
       V\in\mathbb Z_{>0},\quad 1=A+B/n .
\]
The direction has the form $(0,1,r)$, where $rB\le1$ and
$B\ge1/2$. Thus $r=1$ or $2$, and $z/y^r$ is a rational
power of $x$ by the varying relation.

For $r=1$ put $K=z/y$, an integer greater than one. From
$V^n-s\mid UV-s$ and $\gcd(V,V^n-s)=1$ we obtain
\[
 U=V^{n-1}+L(V^n-s),\qquad K=1+VL,\qquad
 x=V^{n-1}K-s(L+1)
\]
for an integer $L>0$. Since $A\le B$, $L$ is small.
The gcd of $K,x$ divides $L+1$. But $K$ is a positive rational
power of $x$, so the smaller divides the larger, and both have
log size bounded below by a positive multiple of $T$.

For $r=2$ we have $A=B=1/2$, $n=1$. If $s=1$ the equality
$z=xy+x+y$ gives $\gcd(y,z)\mid x$, contradicting $\rho(x)=o(T)$
because $y,z$ have common prime weight $T/2+o(T)$.
For $s=-1$ put $E=z/y^2$, small since it is a rational power
of $x$ with $\log E=o(T)$. Then
\[
             x-1=\frac{Ey^2-1}{y-1}
                  =E(y+1)+\frac{E-1}{y-1}.
\]
Clearing the small denominator of $E$ forces $E=1$, contradicting
pair independence. This proves~\eqref{r2alt:gap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r2alt:main}]
Under rational $abc$, Lemmas~\ref{r2alt:lower}
and~\ref{r2alt:bounded} give the two uniform bounds,
Proposition~\ref{r2alt:curves} gives finiteness on curves and
Proposition~\ref{r2alt:deficit} gives the strict deficit.
Finally suppose that~\eqref{r2alt:product} holds and there are
infinitely many solutions. On a subsequence generic on a torus,
the pairs $(b,c)$ are generic on the plane. Apply
\eqref{r2alt:product} at $(-b,-c)$ with $\epsilon=\delta/2$.
Since $\mathcal B(-b)\mathcal B(-c)=b(b+1)c(c+1)$, this gives
\[
 (1-\delta/2)\log(bc)\le(1-\delta)\log(bc)+O_\delta(1),
\]
which is impossible as $c\to\infty$.
\end{proof}

\subsection{A second sufficient input with just four terms}
\begin{corollary}\label{a:four}
There are only finitely many solutions of \eqref{r2alt:problem}
under the following rational
four-term hypothesis. For every $\epsilon>0$ there is a proper
algebraic subset of $\mathbb P^2$ such that positive integers
$X,Y,Z$ with $\gcd(X,Y,Z)=1$ and $[X:Y:Z]$ outside that subset
satisfy, with $W=X+Y+Z$,
\[
     \log W\le(1+\epsilon)\log\operatorname{rad}(XYZW)+O_\epsilon(1).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{a:four}]
First this implies ordinary rational $abc$. Given a primitive
$A+B=C$, substitute $X=A$, $Y=(k-1)A$, $Z=kB$, $W=kC$ and
divide through by the gcd, which divides $k$. For each $\epsilon$
fix an integer $k\ge2$ such that the line $Y=(k-1)X$ is not
contained in the exceptional set. Only finitely many primitive
pairs are excluded, and the extra radical costs $O_k(1)$ in
logarithms.

An infinite family would now yield the generic pairs $(b,c)$ above
satisfying \eqref{r2alt:gap}. Use the identity
\[
               bc+b+(c+1)=(b+1)(c+1).
\]
This is primitive by disjointness of the two row supports. Its
radical is exactly $\operatorname{rad}(b(b+1)c(c+1))$.
The map $(b,c)\mapsto[X:Y:Z]=[bc:b:c+1]$ is birational with inverse
$c=X/Y$, $b=(X+Y)/Z$. Thus the exceptional set pulls back to a
proper set, contrary to genericity and the strict radical bound
when $(1+\epsilon)(1-\delta)<1$.
\end{proof}

This hypothesis is the positive rational case of
\texttt{sharp\_higher\_abc} of~\cite{Sharp}
with $n=3$, degree bound one and both fields $\mathbb Q$. The fourth
coordinate is $-W$. The homogeneous exceptional polynomial concerns
the first three coordinates. For primitive triples the projective
height is $\log W$ and the finite radical counts each prime of
$XYZW$ once. The field terms are constant in this specialization.
We use the statement only as a hypothesis.

\section{An exact enumeration of triples}\label{tr:run}
Vukusic and Ziegler \cite[Question~4]{VZ} report 13 increasing
solutions through $10^3$. For a positive integer $z$ put
\[
 \mathcal D_H(z)=\{2\le x\le H:\operatorname{rad}(x)\mid z\}.
\]
\begin{proposition}[Completeness of the singleton sieve]\label{lem:sieve}
For $3\le H\le10^8$ the following sieve with exact rank tests
returns precisely the increasing triples counted by
$N_{\{0,1\}}(H)$, each once after deduplication.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{lem:sieve}]
For each candidate singleton $z$ in the first row, form this list
by multiplying the distinct primes of $z$ with arbitrary nonnegative
exponents subject to the bound. Nondecreasing order of the prime
factors ensures unique generation. The other two coordinates are
in this list by the first identity. There are two possibilities.

\begin{enumerate}
\item The second singleton is $z+1$. Choose two distinct elements of
$\mathcal D_H(z)$ other than $z$ satisfying $\operatorname{rad}(x+1)\mid z+1$.
\item The second singleton is $y+1$ with $y\ne z$. Loop over $y\in
\mathcal D_H(z)$ with $\operatorname{rad}(z+1)\mid y+1$. The remaining
$x$ is in $\mathcal D_H(z)$ with $\operatorname{rad}(x+1)\mid y+1$.
\end{enumerate}
The conditions are necessary in either case. Every survivor is sorted
and the two valuation matrices are tested separately. Two independent
valuation rows have a nonzero cross product. Divide by its content
and accept precisely when all entries are nonzero and all valuation
rows annihilate it. This gives rank two with no dependent pair.
Deduplicate after sorting, since the sieve can propose the same
triple several times. No heuristic cutoff occurs.
\end{proof}

For this range of $H$, the sieve includes $H+1$ in its factor
table. Every individual valuation is at most $26$, so the cross
products have coordinates of absolute value at most $2\cdot26^2$,
and the dot products fit in signed 32-bit arithmetic. In the list
recursion the test $x\le\lfloor H/p\rfloor$ precedes multiplication
by $p$. The reported counts from the archived run are
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$H$ & $10^3$ & $10^4$ & $10^5$ & $10^6$ & $10^7$ & $10^8$\\
\midrule
Increasing triples & 13 & 22 & 25 & 28 & 28 & 28 \\
Ordered triples & 78 & 132 & 150 & 168 & 168 & 168 \\
\bottomrule
\end{tabular}
\end{center}
The archived run of \texttt{triples.cpp} processed $160\,170\,678$ candidates
before deduplication and exact acceptance. The file
\texttt{triples.csv} records both primitive relations for every
accepted increasing triple. A separate \texttt{triples\_check.py}
verifies each relation by integer powers and tests pairwise
independence by extracting primitive bases. The largest entry in
the list is $890624$. These counts bound neither the largest
possible solution nor the number beyond the search range.
\section{Conclusions}
Under rational $abc$ the two known families account for all
but finitely many triples in the three-shift problem. The first
part of the proof handles independent smaller entries without
a quantitative bound for logarithmic forms. In the second part
that bound is needed to justify comparisons with rational
coefficients of growing height. Theorem~\ref{md:step} extends the analysis to arbitrary fixed
spacings. A pair of smaller columns dependent twice is an intrinsic
source of infinite families. The second unit-step family appears
from the degree-two polynomial in the bounded first-coordinate case.
Theorem~\ref{md:allcounts} gives separate linear and logarithmic
contributions from the exceptional pairs, while
Corollary~\ref{md:four} rules out infinite families for four
offsets in any interval of length $100$ under $abc$. Theorem~\ref{md:dilate}
also gives a necessary height inequality when a spacing varies.
The argument supplies no list of the finitely many exceptions.

For two full rows the unconditional exponent is $1/8$ at every
fixed positive spacing. At unit spacing Theorem~\ref{th:main}
gives a subpower bound and eliminates all power terms in
Theorem~\ref{md:expansion}. Whether a positive coefficient occurs
for any $s>1$ remains open here. For two consecutive full rows
rational $abc$ confines any infinite sequence, after extraction,
to a fixed torus with generic projection and a strict radical
deficit. Either Hypothesis~\ref{hyp:prod} or the four-term
inequality in Corollary~\ref{a:four} rules out such a sequence.
We make no unconditional finiteness claim for Question~4 of~\cite{VZ}.

\section{Code and reproducibility}
The asymptotic and finiteness proofs use no numerical search.
The eight pairs in Corollary~\ref{md:four} are verified by substitution, with
completeness from~\cite[Theorem~3]{VZ}. The description of a
finite search after Theorem~\ref{md:allcounts} needs only a
specified $abc$ constant and is not used to certify the proof.
The directory \path{XIIc/} in the common Zenodo supplement~\cite{data},
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981},
contains the following files for Section~\ref{tr:run}. Paths here
are relative to that directory.
\begin{itemize}
\item \path{run.sh} compares the checker output with
\path{triples_check.txt}. With \texttt{FULL=1} it also rebuilds
the enumerator and compares its full output with the archived CSV.
\item \path{triples.cpp} enumerates the singleton supports,
tests both ranks and writes sorted triples and primitive vectors.
\item \path{triples.csv} records the 28 increasing triples found
through $10^8$, with the two exponent vectors in column order.
\item \path{triples_check.py} checks the two relations by exact
exponentiation, tests pair independence via primitive bases,
and tabulates the counts. It verifies the recorded witnesses.
Completeness of the enumeration depends on running the sieve
of Proposition~\ref{lem:sieve} over the entire range.
\end{itemize}
The following commands check the archive with Python~3.9 or later
and regenerate the table using GNU C++17 with OpenMP on the CPU.
The two integer arrays together require about $800$ MB at $10^8$.
\begin{verbatim}
python3 triples_check.py triples.csv
g++ -O3 -std=c++17 -fopenmp triples.cpp -o triples
./triples 100000000 > regenerated.csv
python3 triples_check.py regenerated.csv
cmp triples.csv regenerated.csv
\end{verbatim}
The finite run supplies no upper bound on unobserved solutions.

\section*{Use of artificial intelligence}
ChatGPT and Codex assisted with literature searches, exploration and
review of arguments, and editing of the exposition.

\end{document}